\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor,tikz}
\definecolor{ink}{HTML}{184D63}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={The critical random-cluster model on transitive graphs with cluster weight below two},pdfauthor={Yan Ru Pei},pdfkeywords={random-cluster model, FK percolation, transitive graphs, quadratic growth, slabs, phase transition, continuity, renormalization}}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}
\newcommand{\cF}{\mathcal F}
\newcommand{\cG}{\mathcal G}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cN}{\mathcal N}
\newcommand{\cU}{\mathcal U}
\newcommand{\cV}{\mathcal V}
\newcommand{\conn}{\leftrightarrow}
\newcommand{\nconn}{\not\leftrightarrow}
\newcommand{\fr}{\phi^0}
\newcommand{\wi}{\phi^1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\title{\bfseries The critical random-cluster model on transitive graphs\\ with cluster weight below two}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 24, 2026\\[3pt]\small\url{https://doi.org/10.5281/zenodo.25620835}}
\begin{document}
\maketitle
\begin{abstract}
We consider the random-cluster model with cluster weight \(1\le q<2\) and constant couplings on infinite, connected, locally finite, vertex-transitive graphs. We prove that there is no infinite cluster at the critical point, neither for the free nor for the wired measure, whenever the critical point is finite. So the two measures agree there. For \(q=1\) this was reported before, also in the more general setting below. For \(1<q<2\) it was proved for graphs of at least cubic growth, by Hutchcroft and in recent preprints of Wu and Yang and of the author, and for some planar lattices, and the new case is quadratic growth. We treat more generally all models with couplings of finite range that are invariant under a lattice of translations of the plane, for example slabs \(\Z^2\times F\) with a finite graph \(F\), and \(\Z^2\) with translation-invariant couplings of finite range whose edges connect \(\Z^2\). We do not need planarity, a reflection or a rotation. The proof depends on two inequalities from a recent preprint of Wu and Yang. With them we show that if there were an infinite cluster at the critical point, then large boxes would be joined with probability close to one to the boundary of every surrounding domain, and to each other at distance \(m\) in a domain of diameter of order \(m^3\), even with free boundary conditions. From this we find connections in two directions, at length \(n\) in one of them and \(n^3\) in the other, and then an infinite cluster slightly below the critical point.
\end{abstract}

\section{Introduction}

\subsection{Results}

The question whether a model of percolation type has an infinite cluster at its critical point is classical. This paper is about the random-cluster model with cluster weight \(1\le q<2\). The definitions are in Section~\ref{ss:model}. As usual \(\fr\) and \(\wi\) are the free and the wired measure, \(\theta^0(\beta)\) and \(\theta^1(\beta)\) are the probabilities that there is an infinite cluster under these measures, and \(\beta_c\in(0,\infty]\) is the infimum of all \(\beta\) with \(\theta^1(\beta)>0\).

\begin{theorem}\label{th:trans}
Let \(G\) be an infinite, connected, locally finite, vertex-transitive graph, let all edges have the same coupling \(J>0\), and let \(1\le q<2\). If \(\beta_c<\infty\), then \(\theta^0(\beta_c)=\theta^1(\beta_c)=0\) and \(\fr=\wi\) at \(\beta_c\).
\end{theorem}

The condition \(\beta_c<\infty\) excludes exactly the graphs of linear growth. For these \(\beta_c=\infty\), and for all others \(\beta_c<\infty\) by a theorem of Duminil-Copin, Goswami, Raoufi, Severo and Yadin \cite{DGRSY} on independent percolation and the comparison of the two models.

The growth of a transitive graph is at most linear, quadratic, or at least cubic, by theorems of Trofimov \cite{Tr} and of Tessera and Tointon \cite{TT}, see Section~\ref{se:end}. For graphs of at least cubic growth Theorem~\ref{th:trans} was proved before, partly in recent preprints, and Section~\ref{se:end} says which results we quote for this. What is new is the case of quadratic growth for \(1<q<2\), apart from the planar lattices in Section~\ref{ss:known}. It follows from the next theorem, which does not assume transitivity. The precise form of its assumption (P) is in Section~\ref{ss:model}. It says that the graph is connected, that its vertices are placed in the plane, finitely many in every bounded set, that the edges have bounded length, and that the couplings \(J_{xy}\) are invariant under maps that act on the plane as the translations of a lattice of rank two.

\begin{theorem}\label{th:main}
Assume \textup{(P)} and \(1\le q<2\). Then \(0<\beta_c<\infty\), \(\theta^0(\beta_c)=\theta^1(\beta_c)=0\), and \(\fr=\wi\) at \(\beta_c\).
\end{theorem}

Several vertices can have the same place, and the maps can permute them. Here are some examples, all with \(1\le q<2\). Section~\ref{ss:known} says what was known before.

\begin{corollary}\label{co:slab}
The conclusions of Theorem~\textup{\ref{th:main}} hold in the following cases.
\begin{enumerate}
\item[\textup{(i)}] \(\Z^2\) with couplings \(J_{xy}=J(x-y)\) of finite range for which the edges connect \(\Z^2\). No symmetry of \(J\) except \(J(x)=J(-x)\) is assumed.
\item[\textup{(ii)}] The slab \(\Z^2\times F\), where \(F\) is a finite connected graph, with positive nearest-neighbour couplings that are invariant under the translations of \(\Z^2\). They can depend on the position in \(F\) and on the direction of the edge.
\item[\textup{(iii)}] Every connected and locally finite graph in the plane that is invariant under two linearly independent translations and has finitely many vertices in every bounded set, with positive couplings on its edges that are invariant under the same translations. The edges can cross each other.
\end{enumerate}
\end{corollary}

\begin{proof}
We check (P). In (i) let \(\pi\) be the identity, and in (ii) let \(\pi(x,f)=x\), with \(\tau_a(x,f)=(x+a,f)\). The graph in (ii) is connected, since \(F\) is. In (iii) let \(\pi(x)\) be the position of \(x\). We change the coordinates such that the two translations generate \(\Z^2\). There are finitely many vertices in a fundamental cell, and each of them has finitely many neighbours. So the edges have bounded length.
\end{proof}

\subsection{What was known}\label{ss:known}

For \(q=1\), that is, for independent percolation, the absence of an infinite cluster at the critical point of slabs is a theorem of Duminil-Copin, Sidoravicius and Tassion \cite{DST0}. They also treat finite-range percolation on \(\Z^2\) that is invariant under the reflection and the rotation by \(\pi/2\) \cite[Theorem~2]{DST0}. In this class, with a fixed bound for the range, the probability that \(0\) is in an infinite cluster is a continuous function of the edge probabilities. For percolation with the same probability for all edges, the absence of an infinite cluster at the critical point was recently reported for all quasi-transitive graphs with a nontrivial critical point \cite{OAI}. So for \(q=1\) Theorem~\ref{th:trans} is contained in \cite{OAI}. Demin \cite[Corollary~1.3]{De} reported the same for all summable couplings that are invariant under a group with finitely many orbits of vertices, if the edges form a connected graph and finitely many orbits of edges are enough for more than linear growth. No reflection or rotation is needed there. So for \(q=1\) Theorem~\ref{th:main} and Corollary~\ref{co:slab} are contained in \cite{De}, and we include this value because the proof is the same. For the nearest-neighbour model on \(\Z^2\) the result is known for \(1\le q\le4\), by Duminil-Copin, Sidoravicius and Tassion \cite{DST}, and Duminil-Copin, Li and Manolescu \cite{DLM} extended it to doubly periodic isoradial planar graphs with the corresponding couplings. This includes the triangular and the hexagonal lattice, and the square lattice with different couplings in the two directions. These proofs use planar duality. For \(q>1\) and slabs, or couplings of finite range on a planar lattice, we found only the theorem of Manolescu and Raoufi \cite{MR} that the phase transition is sharp, for all \(q\ge1\) and under symmetry assumptions. The planar lattice and the couplings on it have to be invariant under a lattice of translations, a reflection and a rotation by an angle in \((0,\pi)\). So the new part of Corollary~\ref{co:slab} is, as far as we know, the case \(1<q<2\), apart from the planar lattices above.

Wu and Yang \cite{WY2} proved for \(1<q<2\) that the critical wired measure on \(\Z^d\), \(d\ge3\), with nearest-neighbour couplings has no infinite cluster. Their method applies to unimodular transitive graphs of at least cubic growth \cite{PeFW}. It compares the volume of balls with a power of their radius that is larger than two, and so it does not apply to graphs of quadratic growth. For graphs of exponential growth Hutchcroft \cite{Hut1} proved that the free measure has no infinite cluster at its critical point, for all \(q\ge1\), and for \(q<2\) this carries over to the wired measure \cite{PeFW}.

For \(q=2\) the methods of this paper give nothing. There the exponent \(c_q\) in \eqref{eq:WY} is zero. An inequality of this form with an exponent \(c>0\) that does not depend on the graph would imply that the free measure has infinite clusters whenever the wired one does, and for \(q=2\) this is false on some trees \cite{PP}, \cite[Proposition~3]{PeFW}. For the Ising model, which corresponds to \(q=2\), the absence of an infinite cluster at the critical point was described in \cite{ADTW} as expected for finite-range models on \(\Z^2\) and as proved for nearest-neighbour couplings. We do not know a proof for non-planar models of this kind. For \(q>4\) and nearest-neighbour couplings on \(\Z^2\) the wired measure has an infinite cluster at the critical point \cite{DGHMT}.

\subsection{On the proof}\label{ss:idea}

Suppose that \(\wi\) has an infinite cluster at \(\beta\). Then a large box is joined to infinity with probability close to one. We show that there is an infinite cluster at some \(\beta'<\beta\), so \(\beta\) is not critical. One inequality of Wu and Yang, \eqref{eq:WY} below, shows that the large box is joined to the boundary of every finite domain around it with probability close to one, in the measure with \emph{free} boundary conditions in this domain. This is the property that makes arguments for independent percolation available.

The other inequality, \eqref{eq:sep} below, bounds the probability that two different large clusters come close to two given sets while there is no large cluster near a third set. With it Wu and Yang estimate the probability that two distant boxes meet different large clusters by a sum along a chain of boxes between them. Together with the counting argument of Aizenman, Kesten and Newman \cite{AKN} this gives, in Section~\ref{se:poly}, that two boxes at distance \(m\) are joined with probability close to one in a domain of diameter of order \(m^3\). We use it for the domains \(\Omega_n\) of width \(2n\) and height of order \(n^3\).

In Section~\ref{se:two} we find connections in two directions. For the first one we follow an idea of \cite{DST0}. We look at the place where the cluster of a large box leaves \(\Omega_n\) on the right side, and compare the lengths of the shortest likely intervals at two scales. If these lengths are comparable, we can place two domains such that the path from one box ends between two paths from the other one. The projections of the paths cross, and a gluing lemma shows that they are joined with probability close to one. Since the lengths are bounded by a power of \(n\), this works for most scales \(n=2^k\). It gives a connection from \(0\) to a vector \(v\) whose first coordinate is of order \(n\), but we have no control over the second coordinate. For the second direction we use many disjoint copies of a domain, next to each other in the direction \(v\). If a vertical connection has probability at least \(\frac12\) in one domain, then it is there in one of \(\nu\) copies with probability \(1-2^{-\nu}\), and connections along \(v\) lead to this copy and back. So we can put about \(2^{\nu/2}\) such connections on top of each other. In this way the length of likely vertical connections grows by a large factor for most scales, and it must reach \(n^3\) at infinitely many of them. Finally a long vertical connection must be crossed by the path from a box to the right side of \(\Omega_{8n}\), and this gives a connection in the horizontal direction.

The numbers are chosen in this order: \(\nu\), then a bound \(\Theta\) for the ratio of the lengths at two scales, then the size \(u\) of the boxes, then the scale \(n\), and last \(\beta'\).

In Section~\ref{se:rec} we join a fixed number of boxes in each of the two directions and get crossings of long rectangles, of size \(n\) in one direction and \(n^3\) in the other, with probability \(1-\eta\), where \(\eta\) is as small as we like. Then we show by gluing that if crossings at scale \(N\) fail with probability \(\eta\), then crossings at scale \(mN\) fail with probability at most a constant times \(\eta^2\), because there are many disjoint strips in which one can cross. All events in this recursion are increasing and all boundary conditions are free, so disjoint strips can be compared with independent ones. The condition that starts the recursion involves only a finite graph. So it still holds for a \(\beta'\) that is slightly smaller than \(\beta\), and this gives an infinite cluster at \(\beta'\).

Gluing lemmas of the kind that we use are from \cite{DST0,NTW}, and Manolescu and Raoufi \cite{MR} proved one with a good quantitative bound for random-cluster measures on slabs. In Section~\ref{se:set} we give a complete proof of a variant for finite domains with free boundary conditions and edges of bounded range.

\subsection{What the theorems rest on}\label{ss:rest}

Theorem~\ref{th:main} rests on the two inequalities of Wu and Yang, Theorem~1.2 and Lemma~2.1 of \cite{WY2}. Their paper is a preprint of December 2026 and has not been refereed. Both statements, including the case \(q=1\), have been proved in the proof assistant Lean~4 \cite{SL}. The rest of the proof of Theorem~\ref{th:main} has no formal proof. For graphs of at least cubic growth Theorem~\ref{th:trans} also rests on \cite{PeFW}, which is a preprint of the present author, and for graphs of exponential growth on \cite{Hut1}.

\section{Setting and tools}\label{se:set}

\subsection{The model}\label{ss:model}

Let \(V\) be a countable infinite set and let \(J_{xy}=J_{yx}\ge0\) for \(x\ne y\) in \(V\). The pairs with \(J_{xy}>0\) are called edges, and \(G\) is the graph with vertex set \(V\) and these edges. We write \(|\cdot|\) for the maximum norm on \(\R^2\). In Theorem~\ref{th:main} and in Sections~\ref{se:set} to~\ref{se:rec} we make the following assumption.

\begin{enumerate}
\item[\textup{(P)}] The graph \(G\) is connected. There are a map \(\pi:V\to\R^2\) and a number \(L\ge1\) such that
\begin{itemize}
\item \(\pi^{-1}(B)\) is finite for every bounded \(B\subset\R^2\), and \(|\pi(x)-\pi(y)|\le L\) for every edge \(xy\);
\item for every \(a\in\Z^2\) there is a bijection \(\tau_a\) of \(V\) that preserves \(J\), such that \(\pi(\tau_ax)=\pi(x)+a\) for all \(x\in V\).
\end{itemize}
\end{enumerate}

If the translations form another lattice of rank two in the plane, then (P) holds after a linear change of the coordinates. Several vertices can have the same image under \(\pi\), and \(\tau_a\) can permute them. It follows from (P) that there is a finite set of vertices whose images under the maps \(\tau_a\) cover \(V\), that the degrees of \(G\) are bounded and that \(J\) has finitely many values.

For \(\beta>0\) let \(w_e=e^{\beta J_e}-1\). The random-cluster measure with cluster weight \(q\ge1\) on a finite graph gives a set \(\omega\) of edges, which are called open, a probability proportional to \(q^{k(\omega)}\prod_{e\in\omega}w_e\), where \(k(\omega)\) is the number of clusters, isolated vertices included. For finite \(D\subset V\) let \(\fr_D=\fr_{D,\beta}\) be this measure for the edges with both ends in \(D\), and let \(\partial D\) be the set of vertices of \(D\) that have a neighbour in \(G\) outside \(D\). As \(D\) increases to \(V\), it converges to the free measure \(\fr\). The wired measure \(\wi\) is the limit of the measures on \(D\) in which all vertices outside \(D\) are identified. Let \(\theta^i(\beta)\) be the probability under \(\phi^i\) that there is an infinite cluster, and let \(\beta_c\) be the infimum of all \(\beta\) with \(\theta^1(\beta)>0\).

Assumption (P) implies \(0<\beta_c<\infty\). Indeed, \(\fr\) and \(\wi\) are dominated by independent percolation with parameters \(1-e^{-\beta J_e}\), which has no infinite cluster for small \(\beta\), because \(G\) has bounded degree. They dominate independent percolation with parameters \(w_e/(w_e+q)\), and these converge to \(1\) uniformly as \(\beta\to\infty\). Let \(a_1=(1,0)\) and \(a_2=(0,1)\), let \(B\) be a square with centre \(0\) such that \(\pi^{-1}(B\cap(B+a_i))\ne\emptyset\) for \(i=1,2\), and let \(B'\supset B\) be a larger square such that any two vertices in \(\pi^{-1}(B)\) are joined by a path of \(G\) in \(\pi^{-1}(B')\). Call \(a\in\Z^2\) good if all edges inside \(\pi^{-1}(B'+a)\) are open. If \(a\) and \(a+a_i\) are good, then \(\pi^{-1}(B+a)\) and \(\pi^{-1}(B+a+a_i)\) are in one cluster. Under the independent percolation the good points form a random subset of \(\Z^2\) with finite range of dependence, whose density converges to \(1\) as \(\beta\to\infty\). By a Peierls argument this subset contains an infinite nearest-neighbour path for large \(\beta\).

The following facts hold for all \(q\ge1\) \cite{Gri}. The measures satisfy the FKG inequality. Probabilities of increasing events increase if edges are added or vertices are identified. So \(\fr_D\) increases with \(D\), and it is dominated by \(\fr\). If \(D_1,\dots,D_k\subset D\) are disjoint, then \(\fr_D\) dominates the product of \(\fr_{D_1},\dots,\fr_{D_k}\). Given the states of the edges that are not inside \(D'\subset D\), the law of the edges inside \(D'\) is the random-cluster measure in which vertices of \(D'\) that are joined outside are identified. If two configurations differ in one edge, then their weights differ at most by the factor \(q\max(w_e,w_e^{-1})\). So for \(\beta\) in a compact subset of \((0,\infty)\) there is a \(Z<\infty\) such that
\begin{equation}\label{eq:FE}
 \fr_D(\omega)\le Z^m\,\fr_D(\omega')\quad\text{for all finite \(D\) and all \(\omega,\omega'\) that differ in at most \(m\) edges.}
\end{equation}
We use the FKG inequality often in the following form. If \(E_1,\dots,E_k\) are increasing and \(P(E_1\cup\dots\cup E_k)\ge1-\varepsilon\), then \(P(E_i)\ge1-\varepsilon^{1/k}\) for some \(i\), because \(\prod_iP(E_i^c)\le P(\bigcap_iE_i^c)\le\varepsilon\).

\begin{lemma}\label{le:mix}
Under \(\fr\) and \(\wi\) every event that is invariant under all \(\tau_a\), \(a\in\Z^2\), has probability \(0\) or \(1\).
\end{lemma}

\begin{proof}
This is well known \cite[Section~4.3]{Gri}, and we recall the argument for \(\wi\). Let \(A\) be an event that depends on the edges inside a finite set \(S\), let \(B\) be an increasing event that depends on finitely many edges, and let \(\varepsilon>0\). There is a finite \(D\) such that \(B\) depends on the edges inside \(D\) and has probability at most \(\wi(B)+\varepsilon\) under the measure on \(D\) with all vertices of \(\partial D\) identified. Indeed, if \(D\) contains \(D'\) and all neighbours of \(D'\), then on the edges inside \(D'\) this measure is dominated by the measure on \(D'\) in the definition of \(\wi\). Let \(\tau=\tau_a\) with \(|a|\) so large that \(\tau D\cap S=\emptyset\). Given the edges that are not inside \(\tau D\), the event \(\tau B\) has probability at most \(\wi(B)+\varepsilon\). So \(\wi(A\cap\tau B)\le\wi(A)(\wi(B)+\varepsilon)\), and the same holds for \(A^c\). Since \(\wi(\tau B)=\wi(B)\), it follows that \(|\wi(A\cap\tau B)-\wi(A)\wi(B)|\le\varepsilon\) for all large \(|a|\). The same then holds up to a constant factor for all events \(B\) that depend on finitely many edges, because their indicators are linear combinations of indicators of increasing events. We approximate an invariant event \(E\) by such an event \(A=B\) and get \(\wi(E)=\wi(E)^2\). For \(\fr\) one uses \(\fr_D\) and lower bounds.
\end{proof}

\subsection{Conventions}

Let \(\ell=8L\). By (P) there is an \(R\ge\ell\) such that any two vertices \(x,y\) with \(|\pi(x)-\pi(y)|\le2\ell\) are joined by a path in \(G\) whose vertices \(z\) all satisfy \(|\pi(z)-\pi(x)|\le R\). Distances between vertices or sets of vertices are distances between their images under \(\pi\), in the maximum norm. For \(Y\subset V\) let \(\cN(Y)\) be the set of all vertices at distance at most \(\ell\) from \(Y\). For \(B\subset\R^2\) let \(V(B)=\pi^{-1}(B)\), and let \(B^{(r)}\) be the set of all points at distance at most \(r\) from \(B\). For \(a\in\R^2\) and \(u>0\) let \(S_u(a)=V(\{z:|z-a|\le u\})\) and \(S_u=S_u(0)\).

Paths are self-avoiding paths in \(G\). A path in \(D\) has all its vertices in \(D\), and \(A\conn B\) in \(D\) means that an open path in \(D\) joins a vertex of \(A\) to a vertex of \(B\). To a path we assign its polygon, the union of the segments between the images of consecutive vertices. A point of the polygon has distance at most \(L/2\) from the image of a vertex of the path. By \(C,c\) we denote positive constants that depend only on \((V,J)\), on \(\pi\) and the maps \(\tau_a\), on \(q\) and on a compact range of \(\beta\).

\subsection{Gluing}

In the plane two paths that cross have a common vertex. In our models they only come close to each other. The next lemma says that they are then joined with high probability, if one of them is there with high probability. Such statements go back to \cite{DST0,NTW}, and the version with a power of the small probability is due to Manolescu and Raoufi \cite{MR}. We need it for free boundary conditions in finite domains, for edges of bounded range and in a geometry that is adapted to our use, and we give a complete proof.

Let \(D_A,D_B\subset D_*\subset D\subset V\) be finite, \(A_0\subset D_A\) and \(B_1,B_2\subset D_B\). A \emph{\(B\)-path} is a path in \(D_B\) whose first vertex is in \(B_1\), whose last vertex is in \(B_2\) and which has no other vertex in \(B_2\). Let \(\cC\) be the set of all vertices that are joined to \(A_0\) by an open path in \(D_A\), so \(A_0\subset\cC\). Let \(\cA\) be an event that depends on the edges inside \(D_A\), and let \(\cB\) be the event that there is an open \(B\)-path. We assume
\begin{enumerate}
\item[(G1)] if \(\cA\) occurs, then \(\cC\cap\cN(\gamma)\ne\emptyset\) for every \(B\)-path \(\gamma\), open or not;
\item[(G2)] the distance between \(A_0\) and \(D_B\) is larger than \(\ell\);
\item[(G3)] the distance between \(D_A\) and \(B_1\) is larger than \(R\);
\item[(G4)] \(D_*\) contains all vertices at distance at most \(R\) from \(D_A\cup D_B\).
\end{enumerate}

\begin{lemma}\label{le:glue}
There are \(C<\infty\) and \(\kappa\in(0,1]\) such that under these assumptions
\[
 \fr_D\bigl(\cA\cap\cB\cap\{A_0\nconn B_1\text{ in }D_*\}\bigr)\ \le\ C\,\fr_D(\cA^c)^\kappa .
\]
\end{lemma}

\begin{proof}
Let \(P=\fr_D\), \(\varepsilon=P(\cA^c)\) and \(\cE=\cA\cap\cB\cap\{A_0\nconn B_1\text{ in }D_*\}\). We can assume \(\varepsilon>0\), since otherwise we replace \(\varepsilon\) by an arbitrary positive number. Let \(U=(U_f)\) be independent uniform random variables in \([0,1]\), one for every directed edge of \(D\), that are independent of \(\omega\). Let \(\PP\) be the joint law. We fix an order of \(B_1\) and define an order of the \(B\)-paths. If two \(B\)-paths have different first vertices, the one with the earlier first vertex is smaller. If they have the same first vertex, let \(x\) be the last vertex up to which they agree. If the paths are different, then both continue after \(x\), since a \(B\)-path ends when it meets \(B_2\). The one whose next directed edge has the smaller value of \(U\) is smaller. For \(\omega\in\cB\) let \(\gamma=\gamma(\omega,U)\) be the smallest open \(B\)-path.

Let \(\omega\in\cE\). Let \(K\) be the set of vertices that are joined to \(A_0\) by an open path in \(D_A\setminus\cN(\gamma)\). By (G2), \(A_0\cap\cN(\gamma)=\emptyset\), so \(A_0\subset K\). Let \(\cF\) be the set of all edges of \(G\), open or not, with one end in \(K\) and the other in \(\cN(\gamma)\cap D_A\). Let \(\alpha\ge1\).

\emph{Few contacts.} We show that \(\PP(\cE,|\cF|\le\alpha)\le(2Z)^\alpha\varepsilon\). For \(\omega\) in this event let \(\sigma\) be the configuration in which the edges of \(\cF\) are closed and all others are as in \(\omega\). Every edge in \(\cF\) has an end in \(K\), and \(K\cap\gamma=\emptyset\). So \(\gamma\) is open in \(\sigma\), and since \(\sigma\subset\omega\), we have \(\gamma(\sigma,U)=\gamma(\omega,U)\). The set \(\cC\) for \(\sigma\) is \(K\). Indeed, the open paths in \(D_A\setminus\cN(\gamma)\) do not use \(\cF\), and an edge inside \(D_A\) from \(K\) to a vertex \(y\notin K\) that is open in \(\omega\) has \(y\in\cN(\gamma)\), so it is in \(\cF\). Since \(K\cap\cN(\gamma)=\emptyset\), (G1) shows that \(\cA\) does not occur in \(\sigma\). From \((\sigma,U)\) we find first \(\gamma\), then \(K\), which is \(\cC\) for \(\sigma\), and then \(\cF\). As \(\omega\) and \(\sigma\) differ only on \(\cF\), each \((\sigma,U)\) comes from at most \(2^\alpha\) configurations \(\omega\). By \eqref{eq:FE} the claim follows, for each fixed \(U\).

\emph{Many contacts.} Let \(\omega\in\cE\) and \(|\cF|>\alpha\). Let \(I\) be the set of the ends in \(K\) of the edges in \(\cF\). Every \(a\in I\) has distance at most \(\ell+L\le2\ell\) from \(\gamma\). Since degrees are bounded, there are \(m\ge\alpha/C_1\) elements \(a_1,\dots,a_m\) of \(I\) with mutual distances larger than \(10R\). By the definition of \(R\), applied with \(x=a_i\), there is for every \(i\) a path in \(G\) from \(\gamma\) to \(a_i\) all of whose vertices have distance at most \(R\) from \(a_i\). We take its part from the last vertex in \(\gamma\) to the next vertex in \(K\). This is a path \(\lambda^i=(\lambda^i_0,\dots,\lambda^i_{s_i})\) with \(g_i:=\lambda^i_0\in\gamma\) and \(\lambda^i_{s_i}\in K\), whose inner vertices \(\lambda^i_1,\dots,\lambda^i_{s_i-1}\) are not in \(\gamma\cup K\). We have \(s_i\ge2\), because the distance between \(K\) and \(\gamma\) is larger than \(\ell\ge L\). We call \(\lambda^i\) a link, and choose the points \(a_i\) and the links as a fixed function of \(\gamma\) and \(\omega\). The links are in \(D_*\) by (G4), their inner vertices are not in \(B_1\) by (G3), and different links have distance at least \(8R\). In particular the \(g_i\) are different.

We call \(i\) good if \(g_i\) is the last vertex of \(\gamma\), or if the directed edge of \(\gamma\) that starts at \(g_i\) has a smaller value of \(U\) than the directed edge \((g_i,\lambda^i_1)\).

(a) \emph{Given \(\omega\) and \(\gamma\), at least \(m/2\) of the \(i\) are good with probability at least \(\frac12\).} Write \(\gamma=(\gamma_0,\dots,\gamma_k)\). For \(j<k\) let \(\Phi_j\) be the set of all directed edges \(f\ne(\gamma_j,\gamma_{j+1})\) from \(\gamma_j\) such that some open \(B\)-path starts with \(\gamma_0,\dots,\gamma_j\) and \(f\). A given open \(B\)-path \((\gamma_0,\dots,\gamma_k)\) is the smallest one if and only if \(\gamma_0\) is the first element of \(B_1\) from which there is an open \(B\)-path, and for every \(j<k\) the value of \(U\) at \((\gamma_j,\gamma_{j+1})\) is smaller than its values on \(\Phi_j\). So under the conditional law the values at edges that start at different vertices are still independent. Let \(g_i=\gamma_j\) with \(j<k\). If \((g_i,\lambda^i_1)\in\Phi_j\), then \(i\) is good. If not, then the value at \((g_i,\lambda^i_1)\) is still uniform and independent of the value at \((\gamma_j,\gamma_{j+1})\), which has the law of the minimum of \(|\Phi_j|+1\) uniform variables, and \(i\) is good with probability \((|\Phi_j|+1)/(|\Phi_j|+2)\ge\frac12\). So the number of good \(i\) dominates a binomial variable with parameters \(m\) and \(\frac12\).

(b) \emph{Surgery.} For a set \(T\) of good indices let \(\sigma=\omega^T\) be the configuration in which for every \(i\in T\) all edges of \(\lambda^i\) are open, all other edges at the inner vertices of \(\lambda^i\) are closed, and all other edges are as in \(\omega\). Since inner vertices are not in \(\gamma\cup K\), the path \(\gamma\) and all edges between vertices of \(K\) that are open in \(\omega\) are open in \(\sigma\). An edge that is open in \(\sigma\) and is in no link \(\lambda^i\), \(i\in T\), is open in \(\omega\) and has no inner vertex as an end.

(c) \emph{\(\gamma(\sigma,U)=\gamma(\omega,U)\).} Suppose that \(\zeta=(\zeta_0,\zeta_1,\dots)\) is a \(B\)-path that is open in \(\sigma\) and smaller than \(\gamma=\gamma(\omega,U)\).

First let \(\zeta_0=\gamma_0\), and let \(j\) be the largest index with \(\zeta_h=\gamma_h\) for all \(h\le j\). Then \(\zeta_{j+1}\) and \(\gamma_{j+1}\) exist, they are different, and \(U\) is smaller at \((\gamma_j,\zeta_{j+1})\) than at \((\gamma_j,\gamma_{j+1})\). Let \(i>j\) be the smallest index for which \(\zeta_i\in\gamma\cup B_2\) or the edge \(\zeta_{i-1}\zeta_i\) is in a link with index in \(T\). The edges of \(\zeta\) between \(\zeta_j\) and \(\zeta_{i-1}\) are open in \(\omega\). Suppose that \(\zeta_{i-1}\zeta_i\) is in the link \(\lambda^h\), \(h\in T\). If \(\zeta_{i-1}\) were an inner vertex of \(\lambda^h\), then \(i-1>j\) as \(\zeta_j\in\gamma\), and the edge \(\zeta_{i-2}\zeta_{i-1}\) would be in the link too, against the choice of \(i\). If \(\zeta_{i-1}=g_h\in\gamma\), then \(i-1=j\) and \(\zeta_{j+1}=\lambda^h_1\), and this contradicts that \(h\) is good. So \(\zeta_{i-1}\) is the end of \(\lambda^h\) in \(K\). But then \(\gamma_j\) is joined in \(\omega\) to \(K\), hence \(A_0\conn B_1\) in \(D_*\), a contradiction. So \(\zeta_{i-1}\zeta_i\) is in no such link, and \(\zeta_j,\dots,\zeta_i\) is open in \(\omega\). If \(\zeta_i=\gamma_h\), then \(h>j\), because \(\zeta\) is self-avoiding, and \((\gamma_0,\dots,\gamma_j,\zeta_{j+1},\dots,\zeta_i,\gamma_{h+1},\dots,\gamma_k)\) is a \(B\)-path that is open in \(\omega\) and smaller than \(\gamma\). If \(\zeta_i\in B_2\setminus\gamma\), the same holds for \((\gamma_0,\dots,\gamma_j,\zeta_{j+1},\dots,\zeta_i)\). Both contradict the choice of \(\gamma\).

Now let \(\zeta_0\ne\gamma_0\). Then \(\zeta_0\) is earlier in \(B_1\), so in \(\omega\) no open \(B\)-path starts at \(\zeta_0\). Hence \(\zeta_0\notin B_2\), and \(\zeta_0\notin\gamma\), since otherwise the part of \(\gamma\) from \(\zeta_0\) on would be such a path. Let \(i\ge1\) be the smallest index as above. Suppose that \(\zeta_{i-1}\zeta_i\) is in the link \(\lambda^h\), \(h\in T\). As \(\zeta_0\in B_1\) is not an inner vertex, \(\zeta_{i-1}\) is not an inner vertex for the same reason as above, and \(\zeta_{i-1}\ne g_h\) as \(\zeta_{i-1}\notin\gamma\). So \(\zeta_{i-1}\in K\), and in \(\omega\) the vertex \(\zeta_0\in B_1\) is joined to \(A_0\) in \(D_*\), a contradiction. So \(\zeta_0,\dots,\zeta_i\) is open in \(\omega\), and with the rest of \(\gamma\), if \(\zeta_i\in\gamma\), it is an open \(B\)-path from \(\zeta_0\), a contradiction.

(d) \emph{\(T\) and \(\omega\) from \(\sigma\).} Let \((\sigma,U)\) with \(\sigma=\omega^T\) be given. By (c) we know \(\gamma\). We claim that \(\{g_i:i\in T\}\) is the set of all \(g\in\gamma\) from which there is a path to \(A_0\) in \(D_*\) that is open in \(\sigma\) and has no other vertex in \(\gamma\). For \(i\in T\) the link \(\lambda^i\) and then a path in \(K\) are such a path. Conversely, let such a path from \(g\) be given. It must use an edge of a link with index in \(T\), since otherwise \(A_0\conn B_1\) in \(D_*\) for \(\omega\). Consider the first such edge, in \(\lambda^h\) say. It is not entered from an inner vertex, and not from the end in \(K\), since then \(\gamma\) and \(K\) would be joined in \(\omega\). So it is entered from \(g_h\in\gamma\), and \(g=g_h\). This proves the claim. The configurations \(\omega\) and \(\sigma\) differ only in edges that have an end at distance at most \(2R\) from some \(g_i\), \(i\in T\). There are at most \(C_2|T|\) such edges. So for given \(U\) and \(s\) each \(\sigma\) comes from at most \(2^{C_2s}\) pairs \((\omega,T)\) with \(|T|=s\).

(e) \emph{Counting.} Let \(\cE'\) be the event that \(\cE\) occurs, \(|\cF|>\alpha\) and at least \(m/2\) of the \(i\) are good. By (a), \(\PP(\cE,|\cF|>\alpha)\le2\,\PP(\cE')\). Let \(n_0=\lceil\alpha/(2C_1)\rceil\) and \(1\le s\le n_0\). For fixed \(U\) every \(\omega\in\cE'\) has at least \(\binom{n_0}s\ge(n_0/s)^s\) sets \(T\) of \(s\) good indices. By \eqref{eq:FE} and (d),
\[
 \Bigl(\frac{n_0}s\Bigr)^sP(\cE'\mid U)\ \le\ \sum_{\omega,T}P(\omega)\ \le\ Z^{C_2s}\sum_{\omega,T}P(\omega^T)\ \le\ (2Z)^{C_2s}.
\]
If \(n_0\ge4(2Z)^{C_2}\), we take \(s=\lceil n_0/(4(2Z)^{C_2})\rceil\), so that \(s/n_0\le\frac12(2Z)^{-C_2}\) and \(P(\cE'\mid U)\le2^{-s}\). So \(\PP(\cE,|\cF|>\alpha)\le Ce^{-c\alpha}\) for all \(\alpha\ge1\).

Now let \(\alpha=\delta\log(1/\varepsilon)\), where \(\delta>0\) is so small that \(\delta\log(2Z)\le\frac12\). If \(\alpha\ge1\), then \(P(\cE)\le\varepsilon^{1/2}+C\varepsilon^{c\delta}\). If \(\alpha<1\), then \(\varepsilon\) is bounded below, and the claim holds with a suitable \(C\).
\end{proof}

\section{Arms and local uniqueness}\label{se:arms}

\subsection{The inequalities of Wu and Yang}\label{ss:WY}

Let \(P\) be the random-cluster measure with \(1\le q<2\) on a finite graph with edge weights, and let \(c_q=\bigl(\frac{2-q}{500}\bigr)^2\). Let \(n>0\). We call an open cluster \emph{large} if it has at least \(n\) vertices. For sets \(A,A',S\) of vertices let \(\cD(A,A')\) be the event that there are two different large clusters, one of which meets \(A\) and the other \(A'\), and let \(\cV(S)\) be the event that no large cluster meets \(S\). Then
\begin{equation}\label{eq:sep}
 P\bigl(\cD(A,A')\cap\cV(S)\bigr)\ \le\ P\bigl(\cD(A,A')\bigr)\,P\bigl(\cV(S)\bigr)^{c_q}.
\end{equation}
This is \cite[Theorem~1.2]{WY2}, in the case where every vertex has weight one. For a set \(T\) of vertices let \(P^T\) be the random-cluster measure on the graph in which all vertices of \(T\) are identified. Then
\begin{equation}\label{eq:WY}
 P(S\nconn T)\ \le\ P^T(S\nconn T)^{c_q}.
\end{equation}
This is \cite[Lemma~2.1]{WY2}. Both are stated there for \(1<q<2\), and for \(q=1\) they follow by continuity in \(q\).

In the rest of this section and in Sections~\ref{se:poly} and~\ref{se:two} we fix \(1\le q<2\) and a \(\beta>0\) with \(\theta^1(\beta)>0\), and we do not write \(\beta\). By Lemma~\ref{le:mix} there is an infinite cluster \(\wi\)-almost surely, so
\[
 \varepsilon(u):=\wi(S_u\nconn\infty)^{c_q}\ \to\ 0\qquad(u\to\infty).
\]

\begin{lemma}\label{le:arm}
Let \(z\in\Z^2\) and let \(D\supset S_u(z)\) be finite. Then \(\fr_D(S_u(z)\nconn\partial D\text{ in }D)\le\varepsilon(u)\).
\end{lemma}

\begin{proof}
By translation let \(z=0\). An infinite open path from \(S_u\) contains an open path in \(D\) from \(S_u\) to \(\partial D\). Let \(D'\) be a finite set that contains \(D\) and all neighbours of vertices of \(D\), and consider the measure on \(D'\) in which the vertices outside \(D'\) are identified. Given the edges that are not inside \(D\), the law of the edges inside \(D\) is the random-cluster measure on \(D\) in which some vertices of \(\partial D\) are identified. It is dominated by the measure \(P^T\) for \(P=\fr_D\) and \(T=\partial D\). In the graph in which the vertices of \(T\) are identified, \(S_u\conn T\) is the event that \(S_u\conn\partial D\) in \(D\). With \(D'\) increasing to \(V\) we get \(P^T(S_u\nconn T)\le\wi(S_u\nconn\partial D\text{ in }D)\le\wi(S_u\nconn\infty)\), and the claim follows from \eqref{eq:WY}.
\end{proof}

\subsection{Local uniqueness}

For \(u<M\) and \(a\in\Z^2\) let \(\cU(a;u,M)\) be the event that all open clusters of the graph induced on \(S_M(a)\) that meet \(S_u(a)\) and \(\partial S_M(a)\) are equal.

\begin{lemma}\label{le:uniq}
For every \(u\ge1\) there are \(M=M(u)>u+L\) and \(M'=M'(u)\ge M\) with \(\fr_D(\cU(a;u+1,M))\ge1-\frac1u\) for all \(a\in\Z^2\) and all finite \(D\supset S_{M'}(a)\).
\end{lemma}

\begin{proof}
By Lemma~\ref{le:arm}, \(\fr(S_{u'}\conn\partial D\text{ in }D)\ge1-\varepsilon(u')\) for all \(u'\) and all finite \(D\supset S_{u'}\). So \(\fr\) has an infinite cluster with positive probability. By Lemma~\ref{le:mix} there is an infinite cluster almost surely, and by the argument of Burton and Keane \cite{BK,GKN} there is exactly one. The maps \(\tau_a\) need not form a group, but the argument uses only the following facts: every single \(\tau_a\) preserves \(\fr\), the number of infinite clusters is constant by Lemma~\ref{le:mix}, \eqref{eq:FE} holds in the limit, and \(\partial S_N\) has at most \(CN\) vertices. If \(M\) is large, then with probability close to one the finite clusters that meet \(S_{u+1}\) do not meet \(\partial S_M\), and any two vertices of \(S_{u+1}\) in the infinite cluster are joined in \(S_M\). So \(\fr(\cU(0;u+1,M))\to1\) as \(M\to\infty\). This event depends on finitely many edges, so its indicator is a linear combination of indicators of increasing events that depend on these edges. For increasing \(E\) that depends on the edges inside \(S_M\) and \(D\supset S_{M'}\) we have \(\fr_{S_{M'}}(E)\le\fr_D(E)\le\fr(E)\), and the left side converges to the right side as \(M'\to\infty\). This proves the claim for \(a=0\), and for other \(a\) it follows by translation.
\end{proof}

We fix the numbers \(M(u)\) and \(M'(u)\). For \(z\in\Z^2\) let \(\cU_u(z)=\cU(z;u+1,M(u))\), and we say that \(z\) is \emph{deep} in \(D\) if \(S_{M'(u)}(z)\subset D\). For finite \(D\) and \(z,z'\in\Z^2\) let
\[
 \cJ_D(z,z')=\cJ_{D,u}(z,z')
\]
be the event that some open cluster of the graph induced on \(D\) meets \(S_u(z)\) and \(S_u(z')\) and has two vertices at distance larger than \(2M(u)\) from each other. This event is increasing, and it becomes larger if \(D\) becomes larger. If \(|z-z'|>2(M(u)+u)\), it is the event that \(S_u(z)\conn S_u(z')\) in \(D\).

If \(S_M(z')\subset D\) with \(M=M(u)\), then
\begin{equation}\label{eq:trans}
 \cJ_D(z,z')\cap\cJ_D(z',z'')\cap\cU_u(z')\ \subset\ \cJ_D(z,z'').
\end{equation}
Indeed, let \(X\) and \(X'\) be clusters as in the definitions of the first two events. Neither is contained in \(S_M(z')\). So each of them contains an open path in \(S_M(z')\) from \(S_u(z')\) to \(\partial S_M(z')\), and on \(\cU_u(z')\) these paths are joined. Hence \(X=X'\).

\section{Connections in domains of polynomial size}\label{se:poly}

In this section we show that boxes at distance \(m\) are joined with probability close to one in a domain of diameter of order \(m^3\). This excludes that all long connections are extremely long in one direction and short in the other. The method is that of \cite[Sections~3 and~4]{WY2}, which builds on \cite{AKN,Hut0,WY1}. We need only one scale.

\begin{lemma}\label{le:chain}
Let \(P\) be as in Section~\textup{\ref{ss:WY}}, let \(A_0,\dots,A_k\) be sets of vertices with \(P(\cV(A_i))\le\varepsilon\) for all \(i\), where \(k\ge1\), and let \(\vartheta=\varepsilon^{c_q}<1\). Then
\[
 P(\cD(A_0,A_k))\ \le\ (1-\vartheta)^{-\lceil\log_2k\rceil}\sum_{i=1}^kP(\cD(A_{i-1},A_i)).
\]
\end{lemma}

\begin{proof}
Let \(0<j<k\). If \(\cD(A_0,A_k)\) occurs and \(\cV(A_j)\) does not, then there are different large clusters \(X\) and \(Y\) that meet \(A_0\) and \(A_k\), respectively, and a large cluster that meets \(A_j\). The last one is different from \(X\) or from \(Y\), so \(\cD(A_0,A_j)\) or \(\cD(A_j,A_k)\) occurs. With \eqref{eq:sep} we get
\[
 P(\cD(A_0,A_k))\le\vartheta P(\cD(A_0,A_k))+P(\cD(A_0,A_j))+P(\cD(A_j,A_k)).
\]
We take \(j=\lceil k/2\rceil\) and repeat this with the two parts. After \(\lceil\log_2k\rceil\) steps all parts consist of two consecutive sets.
\end{proof}

The next lemma is an average over translations of \cite[Lemma~3.1]{WY2}. The idea is from Aizenman, Kesten and Newman \cite{AKN}.

\begin{lemma}\label{le:akn}
For every \(u\ge1\) there is a \(C_u\) such that for all integers \(N,n\ge1\) and \(\Lambda=S_N\)
\[
 \sum_{z\in\Z^2,\,|z|\le N-C_u}\fr_\Lambda\bigl(\cD(S_{u+1}(z),S_{u+1}(z))\bigr)\ \le\ C_u\,|\Lambda|\,n^{-1/2}.
\]
The sum is empty if \(N<C_u\).
\end{lemma}

\begin{proof}
Let \(u'>u\) be an integer such that any two vertices of \(S_{u+1}\) are joined by a path in \(O=S_{u'}\), and let \(\rho>0\) be the minimum of \(\fr_O(x\conn x')\) over all \(x,x'\in S_{u+1}\). We fix a pair \(x\ne x'\) in \(S_{u+1}\) and a class of \(\Z^2\) modulo \((2u'+1)\Z^2\), and consider the points \(z_1,z_2,\dots\) of this class with \(|z_i|\le N-u'\). The sets \(O_i=\tau_{z_i}O\) are disjoint subsets of \(\Lambda\). Let \(P=\fr_\Lambda\), \(x_i=\tau_{z_i}x\), \(x_i'=\tau_{z_i}x'\), and let \(F_i\) be the event that \(x_i\conn x_i'\) in \(O_i\). Let \(\Sigma_i\) be the \(\sigma\)-algebra of all edges that are not inside \(O_i\), and let
\[
 r_i=P(F_i\mid\Sigma_i),\qquad\xi_i=r_i-1_{F_i}.
\]
Given \(\Sigma_i\), the law of the edges inside \(O_i\) is a random-cluster measure on \(O_i\) in which some vertices may be identified. So it satisfies the FKG inequality, and \(r_i\ge\rho\). Let \(\cD_i\) be the event that \(x_i\) and \(x_i'\) are in different clusters, which are both large, and let \(Y_i=\sum_X\min(|X|/n,1)\), where the sum is over all clusters \(X\) that meet \(O_i\).

If an edge inside \(O_i\) is opened, then either no cluster changes, or two clusters that meet \(O_i\) become one. So \(Y_i\) does not increase. If \(\cD_i\) occurs before but not after, then the two clusters of \(x_i\) and \(x_i'\) have become one, and \(Y_i\) decreases by exactly \(1\). So \(Y_i-1_{\cD_i}\) is a decreasing function of the edges inside \(O_i\). The same holds for \(\xi_i\), and \(E(\xi_i\mid\Sigma_i)=0\). By the FKG inequality for the conditional law, and since \(F_i\cap\cD_i=\emptyset\),
\[
 E(\xi_iY_i)\ \ge\ E(\xi_i1_{\cD_i})=E(r_i1_{\cD_i})\ \ge\ \rho\,P(\cD_i).
\]
For a vertex \(y\) let \(X_y\) be its cluster, and let \(\Xi_y=\sum\xi_i\), where the sum is over all \(i\) with \(O_i\cap X_y\ne\emptyset\). Since \(\min(|X|/n,1)=\sum_{y\in X}1/\max(n,|X|)\), summation over \(i\) gives
\begin{equation}\label{eq:akn1}
 \rho\sum_iP(\cD_i)\ \le\ \sum_{y\in\Lambda}E\Bigl(\frac{\Xi_y}{\max(n,|X_y|)}\Bigr).
\end{equation}

Fix \(y\). We order the \(i\) with \(O_i\cap X_y\ne\emptyset\) by the smallest number of edges in an open path from \(y\) to \(O_i\), and by the size of \(i\) if these numbers are equal. The number for \(i\), and all numbers for other \(i'\) that are not larger than it, are determined by \(\Sigma_i\), because a shortest open path from \(y\) to \(O_i\), and an open path from \(y\) that is not longer and ends in \(O_{i'}\), use no edge inside \(O_i\). So the rank of \(i\) in this order and the set of its predecessors are determined by \(\Sigma_i\). Let \(\Xi^k\) be the sum of the \(\xi_i\) over all \(i\) whose rank is at most \(k\). In \(E((\Xi^k)^2)\) the diagonal terms contribute at most \(k\), since \(|\xi_i|\le1\). Let \(i'\) be a predecessor of \(i\). Given \(\Sigma_i\), \(\xi_i\) is decreasing in the edges inside \(O_i\) and has mean \(0\), and \(\xi_{i'}\) is increasing in these edges, because \(1_{F_{i'}}\) does not depend on them and \(r_{i'}\) is increasing. So \(E(\xi_i\xi_{i'}\mid\Sigma_i)\le0\), and the terms outside the diagonal contribute at most \(0\). Hence \(E((\Xi^k)^2)\le k\).

The cluster \(X_y\) meets at most \(|X_y|\) of the sets \(O_i\), so \(\Xi_y=\Xi^k\) for all \(k\ge\max(n,|X_y|)\). With \(\frac1m=\sum_{k\ge m}\frac1{k(k+1)}\) we get
\[
 E\Bigl(\frac{|\Xi_y|}{\max(n,|X_y|)}\Bigr)\ \le\ \sum_{k\ge n}\frac{E|\Xi^k|}{k(k+1)}\ \le\ \sum_{k\ge n}\frac{k^{1/2}}{k(k+1)}\ \le\ 3n^{-1/2}.
\]
We insert this in \eqref{eq:akn1} and sum over the \((2u'+1)^2\) classes and over all pairs \(x\ne x'\) in \(S_{u+1}\). If \(\cD(S_{u+1}(z),S_{u+1}(z))\) occurs, then one of the events \(\cD_i\) with \(z_i=z\) occurs for some pair. This proves the lemma.
\end{proof}

\begin{proposition}\label{pr:poly}
For every large \(u\) there is an \(N_0(u)\) such that for all integers \(N\ge N_0(u)\) and all \(v\in\Z^2\) with \(|v|\le N^{1/3}\)
\[
 \fr_{S_{2N}}\bigl(\cJ_{S_{2N}}(0,v)\bigr)\ \ge\ 1-3\varepsilon(u).
\]
\end{proposition}

\begin{proof}
Let \(\Lambda=S_N\), and let \(n\) be the integer part of \(N/(4L)\). If \(|z|\le\frac23N\) and \(N\) is large, then a cluster that joins \(S_u(z)\) to \(\partial\Lambda\) is large, because every step of a path changes \(\pi\) by at most \(L\). So \(\fr_\Lambda(\cV(S_u(z)))\le\varepsilon(u)\) by Lemma~\ref{le:arm}. Let \(\vartheta=\varepsilon(u)^{c_q}\), and let \(u\) be so large that \((1-\vartheta)^{-1}\le2^{1/10}\). We can assume \(v\ne0\). For \(v=0\) the claim follows from Lemma~\ref{le:arm} alone, since a cluster that joins \(S_u\) to \(\partial S_{2N}\) has two vertices at distance larger than \(2M(u)\) if \(N\) is large.

Let \(0=a_0,a_1,\dots,a_k=v\) be a nearest-neighbour path in \(\Z^2\) with \(k\le2N^{1/3}\) steps in \(\{a:|a|\le N^{1/3}\}\). For \(|z|\le\frac N2\) we apply Lemma~\ref{le:chain} to \(\fr_\Lambda\) and the sets \(S_u(z+a_i)\). Both \(S_u(z+a_{i-1})\) and \(S_u(z+a_i)\) are contained in \(S_{u+1}(z+a_i)\). So by Lemma~\ref{le:akn}
\[
 \sum_{z\in\Z^2,\,|z|\le N/2}\fr_\Lambda\bigl(\cD(S_u(z),S_u(z+v))\bigr)\ \le\ 2k^{1/10}\cdot k\,C_u|\Lambda|n^{-1/2}.
\]
The number of terms on the left side is at least \(c|\Lambda|\), and \(k^{11/10}n^{-1/2}\le C(L)\,N^{11/30-1/2}\) converges to \(0\) as \(N\to\infty\). So for large \(N\), uniformly in \(v\), there is a \(z\) with \(|z|\le\frac N2\) and \(\fr_\Lambda(\cD(S_u(z),S_u(z+v)))\le\varepsilon(u)\). Here \(\varepsilon(u)>0\), since under \(\wi\) all edges with an end in \(S_u\) are closed with positive probability. With probability at least \(1-3\varepsilon(u)\) neither this event nor \(\cV(S_u(z))\) nor \(\cV(S_u(z+v))\) occurs. Then a large cluster meets \(S_u(z)\) and \(S_u(z+v)\). If \(N\) is large, it has more vertices than \(S_{2M(u)}(p)\) for every point \(p\) of the plane, so it has two vertices at distance larger than \(2M(u)\). Hence \(\fr_\Lambda(\cJ_\Lambda(z,z+v))\ge1-3\varepsilon(u)\). We translate by \(-z\) and use that \(\tau_{-z}\Lambda\subset S_{2N}\).
\end{proof}

For \(n\ge1\) let
\[
 h(n)=54n^3,\qquad \Omega_n=V\bigl([-n,n]\times[-h(n),h(n)]\bigr),
\]
and let \(T_n^+\) and \(T_n^-\) be the sets of all vertices in \(\Omega_n\) for which the first coordinate of the image is larger than \(n-L\) and smaller than \(-n+L\), respectively. We write \(P_n=\fr_{\Omega_n}\).

\begin{corollary}\label{co:side}
Let \(\varepsilon_1(u)=(3\varepsilon(u))^{c_q/2}\). For every large \(u\) there is an \(n_0(u)\) such that for all integers \(n\ge n_0(u)\) there is a sign \(\sigma\) with \(P_n(S_u\nconn T_n^\sigma\text{ in }\Omega_n)\le\varepsilon_1(u)\).
\end{corollary}

\begin{proof}
We use Proposition~\ref{pr:poly} with \(N=27n^3\) and \(v=(2n,0)\), so \(|v|\le N^{1/3}\). Let \(B=S_{54n^3}\). Then \(\Omega_n\) consists of all vertices in \(B\) for which the first coordinate of the image has absolute value at most \(n\), and \(S_u(v)\cap\Omega_n=\emptyset\). So an open path in \(B\) from \(S_u\) to \(S_u(v)\) contains an open path in \(\Omega_n\) from \(S_u\) to \(T=T_n^+\cup T_n^-\). All edges between \(\Omega_n\) and \(B\setminus\Omega_n\) have an end in \(T\). So under \(\fr_B\) and given the edges that are not inside \(\Omega_n\), the law of the edges inside \(\Omega_n\) is dominated by \(P^T\) with \(P=P_n\). Hence \(P^T(S_u\nconn T)\le3\varepsilon(u)\), and \eqref{eq:WY} gives \(P_n(S_u\nconn T)\le(3\varepsilon(u))^{c_q}\). By the FKG inequality one of the two events \(S_u\nconn T_n^\pm\) has at most the square root of this probability.
\end{proof}

\section{Two directions}\label{se:two}

\subsection{One direction}

For integers \(k\) we use the scales \(n=2^k\). The number \(u\) is large and fixed, and \(k\) is at least a number \(k_0(u)\), which we increase a finite number of times below. Let \(\bar u=u-\ell\) and \(\mu=\varepsilon_1(\bar u)^{1/4}\), so that \(\mu\to0\) as \(u\to\infty\). Let \(\sigma_k\) be a sign as in Corollary~\ref{co:side} for \(\bar u\) and \(n=2^k\). For \(I\subset\R\) let \(E_k(I)\) be the event that there is an open path in \(\Omega_{2^k}\) from \(S_{\bar u}\) to a vertex in \(T_{2^k}^{\sigma_k}\) for which the second coordinate of the image is in \(I\). So \(P_{2^k}(E_k(\R))\ge1-\mu^4\).

\begin{lemma}\label{le:int}
For every large \(u\) there is a \(k_0(u)\) such that for every \(k\ge k_0(u)\) there are real numbers \(s_k<t_k\) with
\begin{equation}\label{eq:arcs}
 P_{2^k}\bigl(E_k((-\infty,s_k])\bigr),\ P_{2^k}\bigl(E_k([s_k,t_k])\bigr),\ P_{2^k}\bigl(E_k([t_k,\infty))\bigr)\ \ge\ 1-\mu
\end{equation}
and \(-h(2^k)\le s_k<t_k\le h(2^k)\), so that \(w_k:=t_k-s_k\le108\cdot8^k\), and \(w_k>100L\).
\end{lemma}

\begin{proof}
Let \(t_k\) be the largest \(t\) with \(P_{2^k}(E_k([t,\infty)))\ge1-\mu^2\). It exists because \(\Omega_{2^k}\) is finite. For \(t>t_k\) the FKG inequality gives \(P_{2^k}(E_k((-\infty,t)))\ge1-\mu^2\), and with \(t\downarrow t_k\) we get \(P_{2^k}(E_k((-\infty,t_k]))\ge1-\mu^2\). Let \(s_k\) be the largest \(s\le t_k\) with \(P_{2^k}(E_k([s,t_k]))\ge1-\mu\). In the same way \(P_{2^k}(E_k((-\infty,s_k]))\ge1-\mu\). This proves \eqref{eq:arcs}. Both numbers are in \([-h(2^k),h(2^k)]\), since \(\Omega_{2^k}\) has no vertex outside this range, and \(2h(2^k)=108\cdot8^k\).

Let \(I\) be an interval of length at most \(100L\). There are at most \(C\) edges with an end in \(T_{2^k}^{\sigma_k}\) for which the second coordinate of the image is in \(I\). If they are all closed, then \(E_k(I)\) does not occur, since \(S_{\bar u}\) has no vertex there. So \eqref{eq:FE} gives \(P_{2^k}(E_k(I))\le(2Z)^CP_{2^k}(E_k(I)^c)\), hence \(P_{2^k}(E_k(I)^c)\ge c_1\) with a constant \(c_1>0\) that does not depend on \(u\), \(k\) and \(I\). Let \(u\) be so large that \(\mu<c_1\). Then \(w_k>100L\).
\end{proof}

We fix such numbers \(s_k\), \(t_k\) and \(w_k\) for all \(k\ge k_0(u)\).

\begin{proposition}\label{pr:one}
For every \(\Theta\ge1\) there is a function \(\psi\) with \(\psi(u)\to0\) as \(u\to\infty\), such that for every large \(u\) there is a \(k_0(u)\) with the following property. Let \(k_0(u)\le j\le k-2\), \(\sigma_j=\sigma_k\) and \(w_k\le\Theta w_j\), and let \(n=2^k\). Then there is a \(v=(v_1,v_2)\in\Z^2\) with \(\frac n2\le|v_1|\le n\) and \(|v_2|\le2h(n)\), such that for \(D=V([-2n,2n]\times[-3h(n),3h(n)])\)
\[
 \fr_D(\cJ_D(0,v))\ \ge\ 1-\psi(u).
\]
\end{proposition}

\begin{proof}
We assume \(\sigma_j=\sigma_k=+\). If both signs are \(-\), the same proof applies after a reflection of the first coordinate of \(\pi\). No symmetry of the model is used here. Let \(n'=2^j\le n/4\). We divide \([s_k,t_k]\) into \(\lceil4\Theta\rceil\) intervals of equal length, which is at most \(w_j/4\). By \eqref{eq:arcs} and the FKG inequality one of them, \(I\) say, satisfies
\[
 P_n(E_k(I))\ \ge\ 1-\mu_1,\qquad\mu_1=\mu^{1/\lceil4\Theta\rceil}.
\]
Let \(b\) be an integer such that the centre of \(I+b\) has distance at most \(1\) from \(\frac12(s_j+t_j)\), and let \(v=(n'-n,b)\). Then \(\frac n2\le|v_1|\le n\) and \(|b|\le h(n)+h(n')+1\le2h(n)\). We apply Lemma~\ref{le:glue} with
\[
 A_0=S_{\bar u},\quad D_A=\Omega_{n'},\quad B_1=S_{\bar u}(v),\quad D_B=\tau_v\Omega_n\setminus S_u,
\]
\(B_2\) the set of all vertices in \(D_B\) for which the image \((x_1,x_2)\) satisfies \(x_1>n'-L\) and \(x_2\in I+b\), and with the set \(D_*\) of all vertices at distance at most \(R\) from \(D_A\cup D_B\) in the place of \(D\) and \(D_*\). We have
\[
 \tau_v\Omega_n=V\bigl([n'-2n,n']\times[b-h(n),b+h(n)]\bigr).
\]
So the right sides of the two domains are on the same line \(\{x_1=n'\}\), and \(D_*\subset D\) if \(k_0(u)\) is large. Let \(\cA\) be the event that there are open paths in \(D_A\) from \(S_{\bar u}\) to vertices \(x_+\) and \(x_-\) in \(T_{n'}^+\) for which the second coordinate of the image is at least \(t_j\) and at most \(s_j\), respectively. By \eqref{eq:arcs}, \(\fr_{D_*}(\cA)\ge1-2\mu\). Since \(u=\bar u+\ell\), the distance between \(A_0\) and \(D_B\) is larger than \(\ell\), and this is (G2). (G4) holds by definition. The first coordinate is at least \(-n'\) on \(D_A\) and at most \(n'-n+\bar u\le-3n'+\bar u\) on \(B_1\), so (G3) holds.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.95,>=stealth,every node/.style={font=\small}]
\draw[fill=black!4] (-8.8,-2.9) rectangle (0,2.3);
\draw[fill=ink!12] (-2.6,-1.6) rectangle (0,1.6);
\draw[line width=2pt] (0,-0.17) -- (0,0.13);
\fill (0,0.72) circle (1.4pt) node[right=2pt] {\(t_j\)};
\fill (0,-0.76) circle (1.4pt) node[right=2pt] {\(s_j\)};
\node[right=2pt] at (0,-0.02) {\(I+b\)};
\draw[fill=white] (-1.42,-0.12) rectangle (-1.18,0.12);
\draw[fill=white] (-4.52,-0.42) rectangle (-4.28,-0.18);
\node[below=2pt] at (-1.6,-0.1) {\(S_{\bar u}\)};
\node[below=2pt] at (-4.4,-0.4) {\(S_{\bar u}(v)\)};
\draw[ink,thick] plot[smooth] coordinates {(-1.3,0.12) (-1.45,0.5) (-1.05,0.85) (-0.75,0.7) (-0.4,1.15) (0,1.2)};
\draw[ink,thick] plot[smooth] coordinates {(-1.18,-0.05) (-0.95,-0.5) (-1.1,-0.95) (-0.6,-0.85) (-0.35,-1.2) (0,-1.1)};
\node[ink] at (-1.7,0.7) {\(\alpha_+\)};
\node[ink] at (-0.9,-1.28) {\(\alpha_-\)};
\draw[thick,densely dashed] plot[smooth] coordinates {(-4.28,-0.3) (-3.7,0.4) (-3.2,0.9) (-2.6,0.6) (-2.1,1.1) (-1.5,1.35) (-0.75,1.35) (-0.55,0.8) (-0.75,0.3) (-0.3,0.1) (0,0)};
\node at (-3.75,0.85) {\(\gamma\)};
\node at (-2.2,-1.3) {\(\Omega_{n'}\)};
\node at (-8.2,-2.5) {\(\tau_v\Omega_n\)};
\draw[densely dotted] (0,2.3) -- (0,2.75) node[above] {\(x_1=n'\)};
\end{tikzpicture}
\caption{The proof of Proposition~\ref{pr:one}, not to scale. If a path \(\gamma\) from \(S_{\bar u}(v)\) to the part \(I+b\) of the right side avoids \(S_u\), then it comes close to one of the paths \(\alpha_+\), \(\alpha_-\).}
\label{fi:one}
\end{figure}

\emph{Proof of} (G1), see Figure~\ref{fi:one}. Let \(\cA\) occur, with open paths \(\alpha_+,\alpha_-\) in \(D_A\) from \(S_{\bar u}\) to \(x_+,x_-\). Their vertices are in \(\cC\). Let \(Y_\pm\) be the point with first coordinate \(n'+L\) and the same second coordinate as \(\pi(x_\pm)\). The interval \(I+b\) has length at most \(w_j/4\), its centre has distance at most \(1\) from the centre of \([s_j,t_j]\), and \(w_j>100L\). So the second coordinate of \(Y_+\) is larger and the one of \(Y_-\) is smaller than all elements of \(I+b\). Let \(\Delta\) be the closed curve that goes on a straight line from \(0\) to the image of the first vertex of \(\alpha_+\), along the polygon of \(\alpha_+\) to \(\pi(x_+)\), horizontally to \(Y_+\), vertically to \(Y_-\), horizontally to \(\pi(x_-)\), along the polygon of \(\alpha_-\) backwards, and on a straight line to \(0\). Let \(\gamma\) be a \(B\)-path, let \(z\in B_2\) be its last vertex, and let \(\gamma^*\) be its polygon together with the horizontal segment from \(\pi(z)\) to the line \(\{x_1=n'+2L\}\). This segment has length at most \(3L\). The curve \(\Delta\) is contained in the strip \(\{-n'\le x_1\le n'+L\}\), and both ends of \(\gamma^*\) are outside this strip. So the winding number of \(\Delta\) is \(0\) at both ends. The curve \(\gamma^*\) meets the segment \(Y_+Y_-\) in exactly one point, and it crosses it there, because the polygon of \(\gamma\) is contained in \(\{x_1\le n'\}\). If \(\gamma^*\) did not meet the rest of \(\Delta\), then the winding numbers at its two ends would differ by one. So there is a point \(p\in\gamma^*\) in the rest of \(\Delta\).

Suppose that \(p\) is on one of the two straight lines, so \(|p|\le\bar u\). Then \(p\) is not on the horizontal part of \(\gamma^*\). So some vertex of \(\gamma\) has distance at most \(L/2\) from \(p\) and is in \(S_u\), which contradicts \(\gamma\subset D_B\). So \(p\) is on the polygon of \(\alpha_+\) or \(\alpha_-\) or on one of the horizontal segments between \(\pi(x_\pm)\) and \(Y_\pm\), whose length is at most \(2L\). In all cases \(p\) has distance at most \(2L\) from a vertex in \(\cC\) and at most \(3L\) from a vertex of \(\gamma\). This proves (G1), as \(\ell=8L\).

\emph{Conclusion.} By translation and since \(E_k(I)\) is increasing, with \(\fr_{D_*}\)-probability at least \(1-\mu_1\) there is an open path in \(\tau_v\Omega_n\) from \(S_{\bar u}(v)\) to a vertex whose image \((x_1,x_2)\) satisfies \(x_1>n'-L\) and \(x_2\in I+b\). This path either meets \(S_u\) or contains an open \(B\)-path. So by Lemma~\ref{le:glue}
\[
 \fr_{D_*}\bigl(S_u\conn S_u(v)\text{ in }D_*\bigr)\ \ge\ 1-\mu_1-2\mu-C(2\mu)^\kappa=:1-\psi(u).
\]
If \(k_0(u)\) is large, then \(|v|>2(M(u)+u)\), and the event is \(\cJ_{D_*}(0,v)\). The claim follows, since \(D_*\subset D\).
\end{proof}

\subsection{Most scales are good}

Let \(\Theta\ge2\) and let \(u\) be large. We call \(k\ge k_0(u)\) \emph{good} if there is a \(j\) as in Proposition~\ref{pr:one}, and \emph{bad} otherwise. Let \(k_1<k_2<\cdots\) be the bad \(k\) with a given sign \(\sigma_k\). Then \(k_i\le k_{i+2}-2\), so \(w_{k_{i+2}}>\Theta w_{k_i}\). Since \(1\le w_k\le108\cdot8^k\), there are at most \(2+2\log_\Theta(108\cdot8^{k'})\) bad \(k\le k'\) with this sign. So for all \(k'\ge k_0(u)\)
\begin{equation}\label{eq:bad}
 \#\{k\text{ bad}:k_0(u)\le k\le k'\}\ \le\ 4+\frac{4(7+3k')}{\log_2\Theta}.
\end{equation}

\subsection{One direction improves the other}

For \(k\ge k_0(u)\) and integers \(0\le y\le8^k\) let
\[
 \varrho_k(y)=1-P_{2^k}\bigl(\cJ_{\Omega_{2^k}}(0,(0,y))\bigr),
\]
and let \(\lambda_k\) be the largest integer \(y\le8^k\) with \(\varrho_k(y')\le\frac12\) for all integers \(0\le y'\le y\). We have \(\lambda_k\ge1\), if \(u\) and \(k_0(u)\) are large. Indeed, by Lemma~\ref{le:arm}, with probability at least \(1-2\varepsilon(u)\) there are open paths in \(\Omega_{2^k}\) from \(S_u(0)\) and from \(S_u((0,1))\) to \(\partial\Omega_{2^k}\). Their clusters have two vertices at distance larger than \(2M(u)\), so \(\varrho_k(0)\le\frac12\). Both sets are contained in \(S_{u+1}(0)\). So on \(\cU_u(0)\) the two clusters are equal, and \(\varrho_k(1)\le2\varepsilon(u)+\frac1u\le\frac12\). The numbers \(\lambda_k\) are nondecreasing in \(k\), since the events \(\cJ_D\) and the measures \(\fr_D\) increase with \(D\).

\begin{lemma}\label{le:amp}
Let \(\Theta\ge2\), let \(\nu\ge2\) be an even integer, and let \(r\) be the integer with \(8\nu\le2^r<16\nu\). Let \(u\) be large, let \(k_0(u)\) be large enough, also with respect to \(\nu\), and let \(k\ge k_0(u)\) be good for this \(\Theta\). Then, with the function \(\psi\) from Proposition~\ref{pr:one}, for all integers \(0\le y\le\min(2^{\nu/2}\lambda_k,8^{k+r})\)
\[
 \varrho_{k+r}(y)\ \le\ 2^{\nu/2}\Bigl(2^{-\nu}+10\nu\,\psi(u)+\frac{11\nu}u\Bigr).
\]
\end{lemma}

\begin{proof}
Let \(n=2^k\), \(h=h(n)\), and let \(v\) and \(D\) be as in Proposition~\ref{pr:one}. First let \(y\le\lambda_k\), and let
\[
 \hat D=V\bigl([-8\nu n,8\nu n]\times[-(10\nu+4)h,(10\nu+4)h+y]\bigr).
\]
For \(0\le i\le5(\nu-1)\) let \(z_i=iv\) and \(z_i'=iv+(0,y)\). Since \(|v_1|\le n\) and \(|v_2|\le2h\), the sets \(\tau_{z_i}D\), \(\tau_{z_i'}D\) and \(\tau_{z_i}\Omega_n\) are contained in \(\hat D\), and all these points are deep in \(\hat D\). Consider the following events for the graph induced on \(\hat D\).
\begin{itemize}
\item \(\cJ_{\hat D}(z_{i-1},z_i)\) and \(\cJ_{\hat D}(z'_{i-1},z'_i)\) for \(1\le i\le5(\nu-1)\), and \(\cU_u(z_i)\), \(\cU_u(z'_i)\) for \(0\le i\le5(\nu-1)\). By Proposition~\ref{pr:one} and Lemma~\ref{le:uniq} all these events occur with \(\fr_{\hat D}\)-probability at least \(1-10\nu\psi(u)-10\nu/u\).
\item \(F_i=\cJ_{\tau_{z_{5i}}\Omega_n}(z_{5i},z_{5i}')\) for \(0\le i<\nu\). Since \(|5v_1|\ge\frac52n\), the sets \(\tau_{z_{5i}}\Omega_n\) are disjoint. By the definition of \(\lambda_k\) the event \(F_i\) has probability at least \(\frac12\) under the free measure of \(\tau_{z_{5i}}\Omega_n\). Since \(\fr_{\hat D}\) dominates the product of these measures, some \(F_i\) occurs with \(\fr_{\hat D}\)-probability at least \(1-2^{-\nu}\).
\end{itemize}
If all events in the first item and one \(F_i\) occur, then \eqref{eq:trans} along \(z_0,z_1,\dots,z_{5i},z_{5i}',\dots,z_1',z_0'\) shows that \(\cJ_{\hat D}(0,(0,y))\) occurs. So \(\fr_{\hat D}(\cJ_{\hat D}(0,(0,y))^c)\le2^{-\nu}+10\nu\psi(u)+10\nu/u\).

Now let \(y\le\min(2^{\nu/2}\lambda_k,8^{k+r})\). We write \(y\) as a sum of at most \(2^{\nu/2}\) integers between \(0\) and \(\lambda_k\), and use the last estimate for each of them and for the corresponding translates of \(\hat D\) by \((0,a)\) with \(0\le a\le y\). They are contained in \(\Omega_{2^{k+r}}\), because \(8\nu n\le2^{k+r}\) and
\[
 (10\nu+4)h(n)+8^{k+r}\ \le\ \Bigl(\frac{10\nu+4}{(8\nu)^3}+\frac1{54}\Bigr)h(2^{k+r})\ \le\ \tfrac12h(2^{k+r}).
\]
So the partial sums, as points \((0,a)\), are deep in \(\Omega_{2^{k+r}}\), and \eqref{eq:trans} gives the claim, since the events \(\cU_u\) at these points fail with probability at most \(2^{\nu/2}/u\) in total.
\end{proof}

\begin{proposition}\label{pr:amp}
For every even \(\nu\ge128\) there is a \(u_0(\nu)\) such that for every \(u\ge u_0(\nu)\) there are infinitely many \(n=2^k\) with
\[
 P_n\bigl(\cJ_{\Omega_n,u}(0,(0,y))\bigr)\ \ge\ 1-2^{2-\nu/2}\qquad\text{for all integers }0\le y\le n^3.
\]
\end{proposition}

\begin{proof}
Let \(r\) be as in Lemma~\ref{le:amp} and \(\Theta=2^{100r}\). This fixes the function \(\psi\) in Proposition~\ref{pr:one}. Let \(u\) be so large that the right side in Lemma~\ref{le:amp} is at most \(2^{2-\nu/2}\le\frac12\). Then for all good \(k\)
\begin{equation}\label{eq:grow}
 \lambda_{k+r}\ \ge\ \min(2^{\nu/2}\lambda_k,8^{k+r}).
\end{equation}
Let \(k_*\ge k_0(u)\), let \(m\ge1\), and consider \(k_*,k_*+r,\dots,k_*+(m-1)r\). By \eqref{eq:bad} at most \(4+\frac{4(7+3(k_*+mr))}{100r}\) of these numbers are bad, and this is at most \(\frac m4\) if \(m\) is large. Suppose that for all good \(k\) among them the minimum in \eqref{eq:grow} is smaller than \(8^{k+r}\). Since \(\lambda_k\) is nondecreasing in \(k\) and \(\lambda_{k_*}\ge1\), it follows that
\[
 2^{\frac\nu2\cdot\frac{3m}4}\ \le\ \lambda_{k_*+mr}\ \le\ 8^{k_*+mr}=2^{3k_*+3mr}.
\]
For large \(m\) this is false, because \(\nu>8r\): we have \(r<4+\log_2\nu\), and \(8(4+\log_2\nu)<\nu\) for \(\nu\ge128\). So there is a good \(k\ge k_*\) for which the minimum is \(8^{k+r}\), and Lemma~\ref{le:amp} gives the claim for \(n=2^{k+r}\). As \(k_*\) is arbitrary, there are infinitely many such \(n\).
\end{proof}

\subsection{The two directions}

\begin{proposition}\label{pr:two}
There is an absolute constant \(C_5\) such that for every \(\delta>0\) there are \(u\ge1/\delta\) and infinitely many \(n\) with the following property. Let \(X=4n\), \(Y=n^3\) and \(D=V([-4X,4X]\times[-C_5Y,C_5Y])\). Then
\[
 \fr_D\bigl(\cJ_{D,u}(0,(X,0))\bigr)\ge1-\delta\qquad\text{and}\qquad\fr_D\bigl(\cJ_{D,u}(0,(0,Y))\bigr)\ge1-\delta .
\]
\end{proposition}

\begin{proof}
Let \(\nu\ge128\) be even, \(u\ge u_0(\nu)\), and let \(n\) be as in Proposition~\ref{pr:amp} and large. The second bound with \(2^{2-\nu/2}\) in the place of \(\delta\) follows from \(\Omega_n\subset D\). Let \(b=54\cdot8^3\), so that \(h(8n)=bn^3\), and let \(z_i=(4n,in^3)\) for integers \(|i|\le b+1\). By Corollary~\ref{co:side} for \(8n\) there is a sign \(\sigma\) such that \(S_u\conn T_{8n}^\sigma\) in \(\Omega_{8n}\) has probability at least \(1-\varepsilon_1(u)\) under \(P_{8n}\). First let \(\sigma=+\). We apply Lemma~\ref{le:glue} with
\begin{gather*}
 A_0=S_u(z_{-b-1}),\qquad D_A=V\bigl([3n,5n]\times[-(b+55)n^3,(b+55)n^3]\bigr),\\
 B_1=S_u,\qquad D_B=\Omega_{8n},\qquad B_2=T_{8n}^+,
\end{gather*}
and with the set \(D_*\) of all vertices at distance at most \(R\) from \(D_A\cup D_B\) in the place of \(D\) and \(D_*\). Let \(\cA\) be the event that \(\cJ_{D_A}(z_{i-1},z_i)\) occurs for \(-b\le i\le b+1\) and \(\cU_u(z_i)\) for \(|i|\le b+1\). Since \(\tau_{z_i}\Omega_n\subset D_A\), the choice of \(n\) and Lemma~\ref{le:uniq} give
\[
 \fr_{D_*}(\cA^c)\ \le\ \varepsilon_2:=(2b+3)\Bigl(2^{2-\nu/2}+\frac1u\Bigr).
\]
(G4) holds by definition. The second coordinate is at most \(-(b+1)n^3+u\) on \(A_0\) and at least \(-bn^3\) on \(D_B\), so (G2) holds. The first coordinate is at most \(u\) on \(B_1\) and at least \(3n\) on \(D_A\), so (G3) holds. If \(\cA\) occurs, then by \eqref{eq:trans} one open cluster of the graph induced on \(D_A\) meets all sets \(S_u(z_i)\). So \(\cC\) contains the vertices of a path \(\alpha\) in \(D_A\) from \(S_u(z_{-b-1})\) to \(S_u(z_{b+1})\). Its polygon is in the strip \(\{3n\le x_1\le5n\}\), and it starts below and ends above \([3n,5n]\times[-bn^3,bn^3]\). The polygon of a \(B\)-path is in \(\{|x_2|\le bn^3\}\), and it starts on the left and ends on the right of this strip. So the two polygons meet, and there are vertices of the two paths at distance at most \(L\). This proves (G1).

By Lemma~\ref{le:glue}, with \(\fr_{D_*}\)-probability at least \(1-\varepsilon_1(u)-\varepsilon_2-C\varepsilon_2^\kappa\) the event \(\cA\) occurs and \(S_u\conn S_u(z_{-b-1})\) in \(D_*\). For large \(n\) the latter event is \(\cJ_{D_*}(0,z_{-b-1})\), and with \(\cA\) and \eqref{eq:trans} we get \(\cJ_{D_*}(0,z_0)\), where \(z_0=(4n,0)\). If \(\sigma=-\), the same argument with \((-4n,in^3)\) in the place of \(z_i\) gives \(\cJ_{D_*}(0,(-4n,0))\) for the reflected sets, and we translate by \((4n,0)\). In both cases the domain is contained in \(D\) with \(C_5=b+56\), if \(n\) is large. Finally, \(\varepsilon_1(u)+\varepsilon_2+C\varepsilon_2^\kappa\) and \(2^{2-\nu/2}\) are at most \(\delta\), if first \(\nu\) and then \(u\) are chosen large enough.
\end{proof}

\section{Crossings and the recursion}\label{se:rec}

\subsection{Crossings of rectangles}

In this section \(X\) and \(Y\) are positive integers. We use the coordinates \((s,t)\) for the point \((sX,tY)\) of the plane, and write \([a,a']\times[b,b']\) for a rectangle in these coordinates. Two points whose first coordinates differ by \(\eta\) have distance at least \(\eta X\), and two points whose second coordinates differ by \(\eta\) have distance at least \(\eta Y\). Let \(m_{XY}=\min(X,Y)\).

A rectangle is \emph{directed} if one side is called its start and the opposite side its end. If these are the sides on \(\{s=a\}\) and \(\{s=a'\}\), it is called horizontal, otherwise vertical. For a directed rectangle \(Q\) let \(\mathrm{st}(Q)\) and \(\mathrm{en}(Q)\) be the sets of vertices in \(V(Q)\) at distance at most \(L\) from the lines through its start and its end, and let \(\mathrm{Cr}(Q)=\{\mathrm{st}(Q)\conn\mathrm{en}(Q)\text{ in }V(Q)\}\). If the distance between the two lines is larger than \(L\), then a path that has vertices on both sides of the strip between them and stays between the lines through the other two sides of \(Q\) contains a path in \(V(Q)\) from \(\mathrm{st}(Q)\) to \(\mathrm{en}(Q)\) or reversed.

For a positive multiple \(N\) of \(4\) we consider the horizontal rectangle \(Q=[a,a+3N]\times[b,b+N]\) and the vertical rectangle \(Q=[a,a+N]\times[b,b+3N]\), with integers \(a,b\), and let
\[
 Q^+=[a-N,a+4N]\times[b-1,b+N+1],\qquad Q^+=[a-1,a+N+1]\times[b-N,b+4N],
\]
respectively. Let \(1-\chi_N(X,Y,\beta)\) be the smaller one of the two probabilities \(\fr_{V(Q^+),\beta}(\mathrm{Cr}(Q))\). It does not depend on \(a\), \(b\) and the choice of the direction. Let \(N_*=4C_5\) with the integer \(C_5\) from Proposition~\ref{pr:two}.

\begin{lemma}\label{le:start}
Let \(1\le q<2\) and \(\theta^1(\beta)>0\). For every \(\eta>0\) there are \(X,Y\ge1/\eta\) and \(\beta'<\beta\) with \(\beta'\ge\beta/2\) such that \(\chi_{N_*}(X,Y,\beta')\le\eta\).
\end{lemma}

\begin{proof}
Let \(N=N_*\) and \(\delta=\eta/(16N)\). Let \(u\), \(n\), \(X\), \(Y\) and \(D\) be as in Proposition~\ref{pr:two} for this \(\delta\), with \(n\) large, and let \(Q=[0,3N]\times[-\frac N2,\frac N2]\). For integers \(i\) with \(-\frac N2\le i\le\frac{7N}2\) let \(x_i=(iX,0)\). The set \(\tau_{x_i}D\) is contained in \([i-\frac N4,i+\frac N4]\times[-\frac N4,\frac N4]\) in the coordinates \((s,t)\), because \(4\le C_5=\frac N4\). So these sets are contained in \(V(Q^+)\), and all \(x_i\) are deep in \(V(Q^+)\) and in \(\tau_{x_i}D\), if \(n\) is large. By Proposition~\ref{pr:two}, Lemma~\ref{le:uniq} and \(1/u\le\delta\), with \(\fr_{V(Q^+),\beta}\)-probability at least \(1-(4N+1)\cdot2\delta>1-\eta\) the events \(\cU_u(x_i)\) occur for all \(i\), and the events \(\cJ_{\tau_{x_i}D}(x_i,x_{i+1})\) for all \(i<\frac{7N}2\). Then by \eqref{eq:trans} an open path in \(V([-N,4N]\times[-\frac N4,\frac N4])\) joins \(S_u(x_{-N/2})\) to \(S_u(x_{7N/2})\), so \(\mathrm{Cr}(Q)\) occurs. For the vertical rectangle we use the points \((0,iY)\) in the same way. The sets \(\tau_{(0,iY)}D\) are contained in \([-\frac N4,\frac N4]\times[i-\frac N4,i+\frac N4]\).

Hence \(\chi_{N_*}(X,Y,\beta)<\eta\). Finally, \(\chi_{N_*}(X,Y,\beta)\) is a continuous function of \(\beta\).
\end{proof}

From here on \(\beta\) is in a fixed compact subset of \((0,\infty)\) and \(q\ge1\).

\subsection{Staircases}

A \emph{staircase} is a sequence \(Q_1,\dots,Q_j\) of directed rectangles that are alternately horizontal and vertical, such that the following holds for \(1\le i<j\). The distance to the empty set is \(+\infty\).
\begin{enumerate}
\item[(S1)] Suppose that \(Q_i=[a,a']\times[b,b']\) is horizontal. Then \(Q_{i+1}=[d,d']\times[h,h']\) with \([d,d']\subset[a,a']\), and the end of \(Q_i\) is on the line \(\{s=d\}\) or \(\{s=d'\}\). Moreover \(h<b\) and \(b'<h'\), and the lines \(\{t=h\}\), \(\{t=h'\}\) have distance at least \(4(i+1)R\) from \(Q_i\). If \(Q_i\) is vertical, the same holds with the two coordinates exchanged.
\item[(S2)] The distance between \(Q_i\cap Q_{i+1}\) and \(Q_1\cup\dots\cup Q_{i-1}\) is at least \(4(i+1)R\).
\item[(S3)] The distance between the end of \(Q_{i+1}\) and \(Q_1\cup\dots\cup Q_i\) and the distance between the start of \(Q_1\) and \(Q_{i+1}\) are at least \(4(i+1)R\).
\item[(S4)] The sides of \(Q_i\) and \(Q_{i+1}\) have length at least \(4(i+1)R\).
\end{enumerate}

\begin{lemma}\label{le:stair}
Let \(Q_1,\dots,Q_j\) be a staircase, \(E_i=V((Q_1\cup\dots\cup Q_i)^{(iR)})\), and let \(D\supset E_j\) be finite. Then
\[
 \fr_D\bigl(\mathrm{st}(Q_1)\conn\mathrm{en}(Q_j)\text{ in }E_j\bigr)\ \ge\ 1-\sum_{i=1}^j\bigl(\delta_i+C\delta_i^\kappa\bigr),\qquad \delta_i=\fr_D(\mathrm{Cr}(Q_i)^c),
\]
with \(\kappa\) from Lemma~\ref{le:glue}.
\end{lemma}

\begin{proof}
Let \(\cG_i=\{\mathrm{st}(Q_1)\conn\mathrm{en}(Q_i)\text{ in }E_i\}\). Then \(\cG_1\supset\mathrm{Cr}(Q_1)\). Let \(1\le i<j\). We apply Lemma~\ref{le:glue} with
\[
 A_0=\mathrm{en}(Q_{i+1}),\quad D_A=V(Q_{i+1}),\quad\cA=\mathrm{Cr}(Q_{i+1}),\quad D_B=E_i,\quad B_1=\mathrm{st}(Q_1),\quad B_2=\mathrm{en}(Q_i),
\]
and \(D_*=E_{i+1}\), so that (G4) holds. If we show (G1), (G2) and (G3), then \(\fr_D(\cG_i\cap\mathrm{Cr}(Q_{i+1})\setminus\cG_{i+1})\le C\delta_{i+1}^\kappa\), and the lemma follows by induction.

The points of \(\pi(\mathrm{en}(Q_{i+1}))\) have distance at most \(2L\) from the end of \(Q_{i+1}\). So by (S3) the distance between \(A_0\) and \(E_i\) is at least \(4(i+1)R-2L-iR>\ell\). In the same way the distance between \(D_A\) and \(B_1\) is larger than \(R\). It remains to show (G1).

By symmetry let \(Q_i=[a,a']\times[b,b']\) be horizontal with its end on \(\{s=a'\}\), and \(Q_{i+1}=[d,a']\times[h,h']\). Let \(\tilde Q=Q_i^{(iR)}\cap\{s\ge d\}\). Every point of \(\tilde Q\) has distance at most \(iR\) from \(Q_i\cap Q_{i+1}=[d,a']\times[b,b']\).

Let \(\gamma\) be a path in \(E_i\) from \(\mathrm{st}(Q_1)\) to \(\mathrm{en}(Q_i)\). Its last vertex is in \(V(\tilde Q)\) by (S4). Let \(\gamma'\) be the longest final part of \(\gamma\) that is contained in \(V(\tilde Q)\), and let \(z\) be its first vertex. By (S3) the first vertex of \(\gamma\) is not in \(V(\tilde Q)\). So \(z\) has a predecessor \(z'\) in \(\gamma\), which is in \(E_i\setminus V(\tilde Q)\) and at distance at most \(L\) from \(z\). By (S2) the distance between \(z'\) and \(Q_1\cup\dots\cup Q_{i-1}\) is at least \(4(i+1)R-iR-L>iR\). So \(\pi(z')\in Q_i^{(iR)}\), and since \(z'\notin V(\tilde Q)\), the point \(\pi(z')\) is in \(\{s<d\}\). So \(z\) has distance at most \(L\) from the line \(\{s=d\}\). Let \(z''\) be the first vertex of \(\gamma'\) that has distance at most \(L\) from \(\{s\ge a'\}\). By (S4) it is not \(z\), so its predecessor is at distance more than \(L\) from \(\{s\ge a'\}\), and \(\pi(z'')\in\{s\le a'\}\). The polygon of the part of \(\gamma'\) from \(z\) to \(z''\) is in the strip \(\{d\le s\le a'\}\) and has distance at most \(iR+L\) from \(Q_i\). We extend it at both ends by horizontal segments of length at most \(L\) to a curve \(\gamma^*\) from \(\{s=d\}\) to \(\{s=a'\}\). By (S1) it is contained in \(Q_{i+1}\) and has distance more than \(2L\) from the lines \(\{t=h\}\) and \(\{t=h'\}\). So it separates in \(Q_{i+1}\) all points at distance at most \(2L\) from the first line from all points at distance at most \(2L\) from the second one.

If \(\cA\) occurs, there is an open path \(\alpha\) in \(V(Q_{i+1})\) from \(\mathrm{en}(Q_{i+1})\) to \(\mathrm{st}(Q_{i+1})\), and its vertices are in \(\cC\). Its polygon is in \(Q_{i+1}\) and meets \(\gamma^*\). A common point has distance at most \(L\) from a vertex of \(\alpha\) and at most \(2L\) from a vertex of \(\gamma\). This proves (G1).
\end{proof}

\subsection{From one scale to a larger one}

Let \(\kappa\) be as in Lemma~\ref{le:glue}, \(m'=\lceil2/\kappa\rceil\ge2\) and \(m=6m'\).

\begin{lemma}\label{le:rec}
There are \(C_3\) and \({X_0}\) such that for all integers \(X,Y\ge{X_0}\) and all multiples \(N\ge4\) of \(4\) the following holds, with \(\chi_N=\chi_N(X,Y,\beta)\).
\begin{enumerate}
\item[\textup{(i)}] \(\chi_{mN}\le(C_3\chi_N^\kappa)^{m'}\).
\item[\textup{(ii)}] Let \(Q\) be a horizontal rectangle \([a,a+18mN]\times[b,b+6N]\) or a vertical rectangle \([a,a+6N]\times[b,b+18mN]\) with integers \(a\), \(b\). Then \(\fr(\mathrm{Cr}(Q)^c)\le C_3\chi_N^\kappa\).
\end{enumerate}
\end{lemma}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.92,>=stealth,every node/.style={font=\small}]
\foreach \x/\y in {-1/0.5,0.5/2,2/0.5,3.5/2} \draw[fill=ink,fill opacity=0.12] (\x,\y) rectangle +(3,1);
\foreach \x/\y in {1/0,2.5/0.5,4/0} \draw[fill=black,fill opacity=0.07] (\x,\y) rectangle +(1,3);
\draw[->,ink,thick] (-0.8,1) -- (0.8,1);
\draw[->,ink,thick] (1.5,1.65) -- (1.5,2.85);
\draw[->,ink,thick] (2.05,2.5) -- (3.35,2.5);
\draw[->,ink,thick] (3,1.9) -- (3,0.65);
\draw[->,ink,thick] (3.55,1) -- (4.85,1);
\draw[->,ink,thick] (4.5,1.65) -- (4.5,2.85);
\draw[->,ink,thick] (5.05,2.5) -- (6.35,2.5);
\node at (-0.3,1.25) {\(G_1\)}; \node at (1.5,0.25) {\(K_1\)}; \node at (0.2,2.5) {\(G_2\)};
\node at (3,3.25) {\(K_2\)}; \node at (3.75,0.25) {\(G_3\)}; \node at (4.5,0.25) {\(K_3\)}; \node at (5.9,2.25) {\(G_4\)};
\end{tikzpicture}
\caption{The staircase in the proof of Lemma~\ref{le:rec}, in the coordinates \((s,t)\). The rectangles \(G_i\) have the size \(3N\times N\), and the rectangles \(K_i\) have the size \(N\times3N\).}
\label{fi:stair}
\end{figure}

\begin{proof}
By the symmetry between the two coordinates in the definitions we consider horizontal rectangles. Let \(b\) be an integer, \(x_i=-N+\frac32(i-1)N\) for \(i\ge1\), and
\begin{align*}
 G_i&=[x_i,x_i+3N]\times\begin{cases}[b+\frac N2,b+\frac{3N}2]&(i\text{ odd}),\\ [b+2N,b+3N]&(i\text{ even}),\end{cases}\\
 K_i&=[x_i+2N,x_i+3N]\times\begin{cases}[b,b+3N]&(i\text{ odd}),\\ [b+\frac N2,b+\frac{7N}2]&(i\text{ even}).\end{cases}
\end{align*}
Here \(G_i\) is directed from left to right, and \(K_i\) is directed upwards for odd \(i\) and downwards for even \(i\). We claim that \(G_1,K_1,G_2,K_2,\dots,G_g\) (see Figure~\ref{fi:stair}) is a staircase for every \(g\), if \(X,Y\ge{X_0}\) with a \({X_0}\) that depends on \(g\). For odd \(i\) the end of \(G_i\) is on the right side of \(K_i\), and \(K_i\) contains the second coordinates of \(G_i\) with a margin of \(\frac N2\) and \(\frac{3N}2\). The end of \(K_i\) is on the upper side of \(G_{i+1}\), and \(G_{i+1}=[x_i+\frac{3N}2,x_i+\frac{9N}2]\times[b+2N,b+3N]\) contains the first coordinates of \(K_i\) with a margin of \(\frac N2\) and \(\frac{3N}2\). For even \(i\) the picture is reflected: \(K_i\) contains the second coordinates of \(G_i\) with margins \(\frac{3N}2\) and \(\frac N2\), and the end of \(K_i\) is on the lower side of \(G_{i+1}\), whose second coordinates are \([b+\frac N2,b+\frac{3N}2]\). For (S2) and (S3) we note that all rectangles before \(G_i\) are in \(\{s\le x_i+\frac{3N}2\}\), while \(K_i\subset\{s\ge x_i+2N\}\). The second coordinates of a point of \(G_i\) and a point of \(K_i\cap G_{i+1}\) differ by at least \(\frac N2\), and the same holds for the end of \(K_i\) in the place of \(K_i\cap G_{i+1}\). The end of \(G_{i+1}\) is on \(\{s=x_i+\frac{9N}2\}\), and all rectangles before \(G_{i+1}\) are in \(\{s\le x_i+3N\}\). The start of \(G_1\) is on \(\{s=-N\}\), and all other rectangles are in \(\{s\ge\frac N2\}\). So all distances in question are at least \(\frac N2m_{XY}\ge2m_{XY}\). This proves the claim. The staircase and its neighbourhood \(E\) of width \((2g-1)R\) are in \(\{b-1\le t\le b+\frac{7N}2+1\}\), if \({X_0}\) is large.

(i) Let \(g=2m\), so that the end of \(G_g\) is on \(\{s=3mN+\frac N2\}\). For \(0\le k<m'\) let \(b_k=6kN+\frac{5N}4\), and let \(D_k\) be the union of the sets \(V(Q^+)\) for the rectangles \(Q\) in the staircase with \(b=b_k\). Then \(D_k\) contains the set \(E\) for this staircase, if \({X_0}\) is large, and it is contained in \(\{6kN+\frac N4\le t\le6kN+\frac{23N}4\}\). So the sets \(D_k\) are disjoint. All \(D_k\) are contained in \(V(\hat Q^+)\) for \(\hat Q=[0,3mN]\times[0,mN]\). By Lemma~\ref{le:stair} and the definition of \(\chi_N\), the start of the staircase is joined to its end in \(E\) with \(\fr_{D_k}\)-probability at least \(1-(2g-1)(\chi_N+C\chi_N^\kappa)\ge1-C_3\chi_N^\kappa\). This path stays in \(\{0\le t\le mN\}\), and it starts in \(\{s<0\}\) and ends in \(\{s>3mN\}\). So \(\mathrm{Cr}(\hat Q)\) occurs. Since \(\fr_{V(\hat Q^+)}\) dominates the product of the measures \(\fr_{D_k}\), this gives (i).

(ii) We can assume \(a=0\). We use the staircase with \(g=12m+2\) and with \(b+N\) in the place of \(b\). Its end is on \(\{s=18mN+\frac{7N}2\}\). As in (i), \(\mathrm{Cr}(Q)\) has probability at least \(1-C_3\chi_N^\kappa\) under \(\fr_D\), where \(D\) is the union of the sets \(V(Q'^+)\) for the rectangles \(Q'\) in the staircase, and \(\fr_D\) is dominated by \(\fr\).
\end{proof}

\subsection{Conclusion}

\begin{proposition}\label{pr:perc}
There are \(\eta>0\) and \({X_1}<\infty\) such that \(\theta^0(\beta)>0\), if \(\chi_{N_*}(X,Y,\beta)\le\eta\) for some integers \(X,Y\ge{X_1}\).
\end{proposition}

\begin{proof}
Let \(N_k=N_*m^k\) and \(p_k=\chi_{N_k}(X,Y,\beta)\). By Lemma~\ref{le:rec}(i) and \(\kappa m'\ge2\) we have \(p_{k+1}\le C_4p_k^2\) with \(C_4=\max(1,C_3)^{m'}\). So if \(p_0\le\eta\), then \(C_4p_k\le(C_4\eta)^{2^k}\). Let \(W_k=6N_k\). The rectangles in Lemma~\ref{le:rec}(ii) with \(N=N_k\) have width \(W_k\) and length \(3W_{k+1}\). We build an infinite staircase from them. Let \(e_{-1}=W_0\), \(f_0=0\), \(e_0=3W_1\), and for \(k\ge0\)
\[
 f_{k+1}=e_{k-1}-W_k-W_{k+1},\qquad e_{k+1}=f_{k+1}+3W_{k+2}.
\]
Let \(Q_{k+1}\) be the rectangle in which the long coordinate is in \([f_k,e_k]\) and the short coordinate is in \([e_{k-1}-W_k,e_{k-1}]\). The long coordinate is \(s\) for even \(k\) and \(t\) for odd \(k\), and the rectangle is directed towards larger values. We check the conditions for \(Q_1,\dots,Q_j\). Since \(m\ge12\), we have \(W_{k+1}\ge12W_k\).

In (S1) for the pair \(Q_{k+1},Q_{k+2}\) the short coordinate of \(Q_{k+2}\) is in \([e_k-W_{k+1},e_k]\subset[f_k,e_k]\), and the long coordinate of \(Q_{k+2}\) is in \([f_{k+1},e_{k+1}]\), which contains \([e_{k-1}-W_k,e_{k-1}]\) with a margin of \(W_{k+1}\) at the lower end and of \(3W_{k+2}-W_{k+1}-W_k\ge W_{k+1}\) at the upper end. In particular \(e_{k+1}\ge e_{k-1}+W_{k+1}\) for all \(k\ge0\). So in all rectangles \(Q_1,\dots,Q_k\) the coordinate that is long for \(Q_{k+1}\) is at most \(e_{k-2}\), where \(k\ge1\) and \(e_{-1}=W_0\) for \(k=1\). On \(Q_{k+1}\cap Q_{k+2}\) it is at least
\[
 e_k-W_{k+1}=f_k+2W_{k+1}=e_{k-2}-W_{k-1}-W_k+2W_{k+1}\ \ge\ e_{k-2}+W_{k+1},
\]
which gives (S2). The end of \(Q_{k+2}\) has the coordinate \(e_{k+1}\ge e_{k-1}+W_{k+1}\), and in \(Q_1,\dots,Q_{k+1}\) this coordinate is at most \(e_{k-1}\). The start of \(Q_1\) is \(\{0\}\times[0,W_0]\), and for \(Q_{k+2}\) the short coordinate is at least \(e_k-W_{k+1}\), which is \(2W_1\) for \(k=0\) and at least \(e_{k-2}+W_{k+1}\ge W_0+W_{k+1}\) for \(k\ge1\). So all distances in (S1), (S2) and (S3) for \(i=k+1\) are at least \(W_{k+1}m_{XY}\ge4(k+2)R\), if \(X,Y\ge{X_1}\) with a suitable \({X_1}\), since \(W_k\) grows geometrically. The sides in (S4) have length at least \(W_km_{XY}\), which is also at least \(4(k+2)R\) if \({X_1}\) is large.

By Lemma~\ref{le:stair} with \(D\) increasing to \(V\) and Lemma~\ref{le:rec}(ii),
\[
 \fr\bigl(\mathrm{st}(Q_1)\conn\mathrm{en}(Q_j)\bigr)\ \ge\ 1-\sum_{k\ge0}\bigl(C_3p_k^\kappa+C(C_3p_k^\kappa)^\kappa\bigr)\ \ge\ \tfrac12
\]
for all \(j\), if \(\eta\) is small enough. The finite set \(\mathrm{st}(Q_1)\) does not depend on \(j\), and the distance between \(\mathrm{en}(Q_j)\) and \(0\) goes to infinity. So \(\fr(\mathrm{st}(Q_1)\conn\infty)\ge\frac12\).
\end{proof}

\subsection{Percolation below \texorpdfstring{\(\beta\)}{beta}}

\begin{theorem}\label{th:open}
Assume \textup{(P)}, and let \(1\le q<2\) and \(\beta>0\). If \(\theta^1(\beta)>0\), then \(\theta^0(\beta')>0\) for some \(\beta'<\beta\).
\end{theorem}

\begin{proof}
The constants \(\eta\) and \({X_1}\) in Proposition~\ref{pr:perc} can be chosen for all parameters in \([\beta/2,\beta]\). By Lemma~\ref{le:start}, applied with \(\min(\eta,1/{X_1})\) in the place of \(\eta\), there are integers \(X,Y\ge{X_1}\) and a \(\beta'\in[\beta/2,\beta)\) with \(\chi_{N_*}(X,Y,\beta')\le\eta\). So \(\theta^0(\beta')>0\).
\end{proof}

\section{Proofs of the main theorems}\label{se:end}

\subsection{Two translation directions}

\begin{proof}[Proof of Theorem~\ref{th:main}]
We have seen in Section~\ref{ss:model} that \(0<\beta_c<\infty\). If \(\theta^1(\beta_c)>0\), then \(\theta^0(\beta')>0\) for some \(\beta'<\beta_c\) by Theorem~\ref{th:open}. This contradicts \(\theta^0\le\theta^1\) and the definition of \(\beta_c\). So \(\theta^0(\beta_c)=\theta^1(\beta_c)=0\).

It remains to show that \(\fr=\wi\) if \(\theta^1=0\). This is well known, and we recall the argument. Let \(E\) be an increasing event that depends on the edges inside a finite set \(\Lambda\), and let \(\varepsilon>0\). For finite \(D\supset\Lambda\) let \(P_D\) be the random-cluster measure on \(D\) with all vertices of \(\partial D\) identified. As \(D\) increases to \(V\), these measures converge to \(\wi\). For finite \(D_0\) with \(\Lambda\subset D_0\subset D\) we have \(P_D(\Lambda\conn\partial D)\le P_D(\Lambda\conn\partial D_0\text{ in }D_0)\), and this converges to \(\wi(\Lambda\conn\partial D_0\text{ in }D_0)\), which is small if \(D_0\) is large. So \(P_D(\Lambda\conn\partial D)\to\wi(\Lambda\conn\infty)=0\). Let \(D\) be such that this probability is at most \(\varepsilon\), and let \(\Delta\) be the set of all vertices of \(D\) that are not joined to \(\partial D\). Given \(\Delta\), the edges between \(\Delta\) and its complement are closed, and the law of the edges inside \(\Delta\) is \(\fr_\Delta\), which is dominated by \(\fr\). So \(P_D(E)\le\varepsilon+P_D(E,\Lambda\subset\Delta)\le\varepsilon+\fr(E)\). Hence \(\wi(E)\le\fr(E)\) for all such \(E\), and since \(\fr\) is dominated by \(\wi\), the two measures are equal.
\end{proof}

\subsection{Transitive graphs}

\begin{proof}[Proof of Theorem~\ref{th:trans}]
Let \(G\) be an infinite, connected, locally finite, vertex-transitive graph, and let \(b(n)\) be the number of vertices in a ball of radius \(n\). The limit \(g\) of \(b(n)^{1/n}\) exists, because \(b(n+m)\le b(n)b(m)\).

\emph{Exponential growth.} Let \(g>1\). Hutchcroft \cite[Corollary~1.6]{Hut1} proved, for all \(q\ge1\), that the free measure has no infinite cluster at the infimum of all \(\beta\) with \(\theta^0(\beta)>0\). By \cite[Corollary~2]{PeFW}, for \(1\le q<2\) this infimum is \(\beta_c\), and \(\theta^0(\beta_c)=0\) implies \(\theta^1(\beta_c)=0\) and \(\fr=\wi\) at \(\beta_c\).

\emph{At least cubic, but not exponential growth.} Let \(g=1\), and suppose that there is a \(c>0\) with \(b(n)\ge cn^3\) for all \(n\ge1\). Since \(g=1\), the graph is amenable, and then its automorphism group is unimodular \cite{SW}. So the claim is \cite[Theorem~4]{PeFW}.

\emph{Slower growth.} Suppose that there is no such \(c\). Then for every \(C\) there are arbitrarily large \(n\) with \(b(n)\le n^3/C\), and a theorem of Tessera and Tointon \cite[Corollary~1.5]{TT} gives \(b(n)\le C'n^2\) for all \(n\ge1\) with some \(C'\). By a theorem of Trofimov \cite{Tr}, in the form of \cite[Theorem~2.1]{TT}, there is a normal subgroup \(\Gamma_0\) of \(\mathrm{Aut}(G)\) with finite orbits such that the group \(\bar\Gamma=\mathrm{Aut}(G)/\Gamma_0\) acts on the set \(\bar V\) of the orbits of \(\Gamma_0\) with finite stabilizers, is finitely generated and has a nilpotent subgroup of finite index. Here \(\bar V\) is the vertex set of the quotient graph \(\bar G=G/\Gamma_0\), in which two orbits are adjacent if there is an edge of \(G\) between them, and \(\bar\Gamma\) acts transitively on it. Every path in \(\bar G\) is the image of a path in \(G\), so balls of radius \(n\) in \(\bar G\) also have at most \(C'n^2\) vertices, and since stabilizers are finite, \(\bar\Gamma\) has at most quadratic growth. Let \(\Gamma_1\) be a torsion-free nilpotent subgroup of \(\bar\Gamma\) of finite index, and let \(r_i\) be the rank of the \(i\)th quotient of its lower central series. By the formula of Bass and Guivarc'h \cite{Ba,Gu} the growth of \(\Gamma_1\) has the exponent \(r_1+2r_2+3r_3+\cdots\), so this sum is at most \(2\). If \(\Gamma_1\) were not abelian, then \(r_1\ge2\) and \(r_2\ge1\), since \(\Gamma_1\) is torsion-free. So \(\Gamma_1\) is isomorphic to \(\Z^d\) with \(d\le2\). It has finitely many orbits on \(\bar V\), and since it is torsion-free, all its elements except the identity act on \(\bar V\) without fixed points. As \(G\) is infinite, \(d\ne0\).

Let \(o_1,\dots,o_k\) be representatives of the orbits of \(\Gamma_1\cong\Z^d\) on \(\bar V\). For \(x\in V\) let \(\pi(x)\) be the unique \(a\in\Z^d\) for which the \(\Gamma_0\)-orbit of \(x\) is \(a\,o_i\) for some \(i\). If \(\tau\) is an automorphism of \(G\) whose class in \(\bar\Gamma\) is \(a\in\Gamma_1\), then \(\pi(\tau x)=\pi(x)+a\) for all \(x\). The set \(\pi^{-1}(0)\) is finite, and its images under such automorphisms cover \(V\). As \(G\) is locally finite, \(|\pi(x)-\pi(y)|\) is bounded for the edges \(xy\).

If \(d=2\), then (P) holds, and Theorem~\ref{th:trans} follows from Theorem~\ref{th:main}. If \(d=1\), then \(\beta_c=\infty\). Indeed, there is an integer \(L\) with \(|\pi(x)-\pi(y)|\le L\) for all edges \(xy\). For \(j\in\Z\) let \(B_j\) be the event that all edges with an end in \(\pi^{-1}([jL,(j+1)L))\) are closed. The number of these edges is bounded, and \(\wi\) is dominated by independent percolation with parameters smaller than one. So \(\wi\)-almost surely \(B_j\) occurs for infinitely many \(j>0\) and infinitely many \(j<0\), and there is no infinite cluster. This was excluded.
\end{proof}

\section*{AI assistance}
AI tools were used to find the proofs, search the literature, carry out separate informal checks of the arguments, and draft the manuscript. Apart from the formal proofs mentioned in Section~\ref{ss:rest}, these checks do not constitute peer review or formal verification.


\begingroup\small
\begin{thebibliography}{99}
\raggedright\setlength{\itemsep}{0pt}
\bibitem{AKN} M. Aizenman, H. Kesten and C. M. Newman, Uniqueness of the infinite cluster and continuity of connectivity functions for short and long range percolation, \emph{Comm. Math. Phys.} \textbf{111} (1987), 505--531. \doi{10.1007/BF01219071}.
\bibitem{ADTW} M. Aizenman, H. Duminil-Copin, V. Tassion and S. Warzel, Emergent planarity in two-dimensional Ising models with finite-range interactions, \emph{Invent. Math.} \textbf{216} (2019), 661--743. \doi{10.1007/s00222-018-00851-4}. \arxiv{1801.04960}.
\bibitem{Ba} H. Bass, The degree of polynomial growth of finitely generated nilpotent groups, \emph{Proc. London Math. Soc.} (3) \textbf{25} (1972), 603--614. \doi{10.1112/plms/s3-25.4.603}.
\bibitem{BK} R. M. Burton and M. Keane, Density and uniqueness in percolation, \emph{Comm. Math. Phys.} \textbf{121} (1989), 501--505. \doi{10.1007/BF01217735}.
\bibitem{De} D. Demin, Strict truncation, criticality and locality for long-range percolation, preprint (2026). \doi{10.5281/zenodo.25134632}.
\bibitem{DGHMT} H. Duminil-Copin, M. Gagnebin, M. Harel, I. Manolescu and V. Tassion, Discontinuity of the phase transition for the planar random-cluster and Potts models with \(q>4\), \emph{Ann. Sci. \'Ec. Norm. Sup\'er.} (4) \textbf{54} (2021), 1363--1413. \doi{10.24033/asens.2485}. \arxiv{1611.09877}.
\bibitem{DGRSY} H. Duminil-Copin, S. Goswami, A. Raoufi, F. Severo and A. Yadin, Existence of phase transition for percolation using the Gaussian free field, \emph{Duke Math. J.} \textbf{169} (2020), 3539--3563. \doi{10.1215/00127094-2020-0036}. \arxiv{1806.07733}.
\bibitem{DLM} H. Duminil-Copin, J.-H. Li and I. Manolescu, Universality for the random-cluster model on isoradial graphs, \emph{Electron. J. Probab.} \textbf{23} (2018), 1--70. \doi{10.1214/18-EJP223}. \arxiv{1711.02338}.
\bibitem{DST0} H. Duminil-Copin, V. Sidoravicius and V. Tassion, Absence of infinite cluster for critical Bernoulli percolation on slabs, \emph{Comm. Pure Appl. Math.} \textbf{69} (2016), 1397--1411. \doi{10.1002/cpa.21641}. \arxiv{1401.7130}.
\bibitem{DST} H. Duminil-Copin, V. Sidoravicius and V. Tassion, Continuity of the phase transition for planar random-cluster and Potts models with \(1\le q\le4\), \emph{Comm. Math. Phys.} \textbf{349} (2017), 47--107. \doi{10.1007/s00220-016-2759-8}. \arxiv{1505.04159}.
\bibitem{GKN} A. Gandolfi, M. S. Keane and C. M. Newman, Uniqueness of the infinite component in a random graph with applications to percolation and spin glasses, \emph{Probab. Theory Related Fields} \textbf{92} (1992), 511--527. \doi{10.1007/BF01274266}.
\bibitem{Gri} G. Grimmett, \emph{The Random-Cluster Model}, Springer, 2006. \doi{10.1007/978-3-540-32891-9}.
\bibitem{Gu} Y. Guivarc'h, Croissance polynomiale et p\'eriodes des fonctions harmoniques, \emph{Bull. Soc. Math. France} \textbf{101} (1973), 333--379. \doi{10.24033/bsmf.1764}.
\bibitem{Hut0} T. Hutchcroft, Locality of the critical probability for transitive graphs of exponential growth, \emph{Ann. Probab.} \textbf{48} (2020), 1352--1371. \doi{10.1214/19-AOP1395}. \arxiv{1808.08940}.
\bibitem{Hut1} T. Hutchcroft, New critical exponent inequalities for percolation and the random cluster model, \emph{Probab. Math. Phys.} \textbf{1} (2020), 147--165. \doi{10.2140/pmp.2020.1.147}. \arxiv{1901.10363}.
\bibitem{MR} I. Manolescu and A. Raoufi, The phase transitions of the random-cluster and Potts models on slabs with \(q\ge1\) are sharp, \emph{Electron. J. Probab.} \textbf{23} (2018), 1--25. \doi{10.1214/17-EJP86}. \arxiv{1604.01299}.
\bibitem{NTW} C. M. Newman, V. Tassion and W. Wu, Critical percolation and the minimal spanning tree in slabs, \emph{Comm. Pure Appl. Math.} \textbf{70} (2017), 2084--2120. \doi{10.1002/cpa.21714}. \arxiv{1512.09107}.
\bibitem{OAI} OpenAI, No percolation at criticality on quasi-transitive graphs, OpenAI Math Release, preprint (September 24, 2026). \url{https://github.com/openai/math}.
\bibitem{PeFW} Y. R. Pei, Free and wired random-cluster measures with cluster weight below two, preprint (2026). \doi{10.5281/zenodo.25617203}.
\bibitem{PP} R. Pemantle and Y. Peres, The critical Ising model on trees, concave recursions and nonlinear capacity, \emph{Ann. Probab.} \textbf{38} (2010), 184--206. \doi{10.1214/09-AOP482}. \arxiv{math/0503137}.
\bibitem{SL} Y. R. Pei, \emph{StatMech, a mathematical physics library for Lean 4}, module \texttt{StatMech.FK.Separation}, theorems \texttt{rc\_separation} and \texttt{rc\_apart\_le} (2026). \url{https://github.com/PeaBrane/statmech-lean}, commit \texttt{926c221bf32ee77692ff157fe2da76ed0f649b30}, with Lean 4.36.0 and Mathlib at commit \texttt{fc4f59e577fe}.
\bibitem{SW} P. M. Soardi and W. Woess, Amenability, unimodularity, and the spectral radius of random walks on infinite graphs, \emph{Math. Z.} \textbf{205} (1990), 471--486. \doi{10.1007/BF02571256}.
\bibitem{TT} R. Tessera and M. C. H. Tointon, A finitary structure theorem for vertex-transitive graphs of polynomial growth, \emph{Combinatorica} \textbf{41} (2021), 263--298. \doi{10.1007/s00493-020-4295-6}. \arxiv{1908.06044}.
\bibitem{Tr} V. I. Trofimov, Graphs with polynomial growth, \emph{Math. USSR-Sb.} \textbf{51} (1985), 405--417. \doi{10.1070/SM1985v051n02ABEH002866}.
\bibitem{WY1} W. Wu and S. Yang, A new proof for \(\theta(p_c)=0\), preprint (2026). \arxiv{2612.32129}.
\bibitem{WY2} W. Wu and S. Yang, Continuity of the phase transition for the random-cluster model with \(1<q<2\), preprint (2026). \arxiv{2612.37386}.
\end{thebibliography}
\endgroup
\end{document}